\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,margin=1.12in,headheight=14pt]{geometry}
\usepackage{fvextra}
\usepackage{graphicx}
\usepackage[hidelinks]{hyperref}
\title[Secondary terms in two Selmer averages]{Secondary terms in two averages of $2$-Selmer groups over the rationals}
\author{}
\author{}
\author{Ashvin A. Swaminathan}
\subjclass[2020]{Primary 11G05; Secondary 11E76, 11M06, 11N45, 11Y35}
\keywords{Elliptic curves, $2$-Selmer groups, binary quartic forms, secondary terms, Dirichlet $L$-functions}
\hypersetup{pdftitle={Secondary terms in two averages of 2-Selmer groups over the rationals},
 pdfauthor={Jef Laga, Artane Siad, and Ashvin A. Swaminathan},pdfkeywords={Elliptic curves, 2-Selmer groups, binary quartic forms, secondary terms, Dirichlet L-functions}}
\date{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\DeclareMathOperator{\Vol}{Vol}
\DeclareMathOperator{\cond}{cond}
\DeclareMathOperator{\Sel}{Sel}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\Avg}{Avg}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Ht}{\mathrm{H}}
\newcommand{\cE}{\mathcal E}
\newcommand{\Esf}{\mathcal E(\varnothing)}
\newcommand{\dif}{\mathrm{d}}
\newcommand{\dd}{\,\dif}
\newcommand{\eps}{\epsilon}
\newcommand{\Leg}[1]{\left(\frac{\cdot}{#1}\right)}
\DefineVerbatimEnvironment{certificate}{Verbatim}{fontsize=\scriptsize,breaklines=true,breakanywhere=true,breaksymbolleft={\tiny$\hookrightarrow$},breakautoindent=true}
\begin{document}
\begin{abstract}
We prove that the average size of the $2$-Selmer group of an elliptic curve over $\Q$ of height less than $X$ is $3+cX^{-1/12}$, up to an error smaller than $X^{-1/12}$ by a power of $X$, where $c$ is an explicit negative constant. This holds for all curves and for the curves of squarefree reduced discriminant, for each sign of the discriminant and for the two signs together. The constant is a combination of real periods and central values of quadratic Dirichlet $L$-functions. For squarefree reduced discriminant the constant involves only four characters, and the average is eventually smaller for negative discriminant than for positive discriminant. 
\end{abstract}
\maketitle

\medskip
\noindent\textbf{Provenance.} The questions and early progress in this note grew out of joint work by Jef Laga, Artane Siad, and Ashvin Swaminathan beginning in December 2024. The final proof was produced using AxiomProver (Axiom Math), Claude, and ChatGPT by Ashvin Swaminathan.
\bigskip

\section{Introduction}\label{sec:intro}
The average size of the $2$-Selmer group of an elliptic curve over $\Q$, with the curves ordered by height, is three. Bhargava and Shankar proved this, and proved the same limit in a large class of families defined by local conditions \cite[Theorems 1.1 and 3.1]{BS}. The rate at which the average approaches three carries finer information about the family. Shankar and Taniguchi isolated a term of order $X^{3/4}$ in the sum of the Selmer sizes up to height $X$, with a power saving in the remainder \cite[Theorems 1 and 5]{ST}. Since the number of curves grows as $X^{5/6}$, a nonzero coefficient of this term produces a slowly decaying correction of order $X^{-1/12}$ to the average. Secondary terms of this kind also occur in the count of cubic fields by discriminant \cite[Theorem 3]{BST}, \cite[Theorem 1.1]{TT}.

We determine this coefficient for all curves and for the curves of squarefree reduced discriminant, for each sign of the discriminant. It is negative in every case, so the average approaches three from below. The answer depends on a second sign, the sign of the leading coefficient of a binary quartic form. The two leading signs carry different arithmetic weights even in the squarefree family, and different real weights when the discriminant is positive.

\subsection{The two averages}
For an elliptic curve $E/\Q$, the group $\Sel_2(E/\Q)$ consists of the classes in $H^1(\Q,E[2])$ whose restriction at every place $v$ lies in the image of the Kummer map from $E(\Q_v)/2E(\Q_v)$. In particular,
\[
 s_2(E)\coloneqq |\Sel_2(E/\Q)|\ge 2^{\operatorname{rank} E(\Q)}.
\]
We represent $E$ by an integral short equation $E_{A,B}\colon y^2=x^3+Ax+B$ and write
\begin{equation}\label{eq:height}
 \Delta(E_{A,B})\coloneqq-4A^3-27B^2,\qquad \Ht(E_{A,B})\coloneqq\max(4|A|^3,27B^2)
\end{equation}
for its reduced discriminant and height. We require $\Delta(E_{A,B})\ne0$. We call $(A,B)$ \emph{short-primitive} at $p$ if $p^4\nmid A$ or $p^6\nmid B$. Each rational isomorphism class has a unique integral short equation that is short-primitive at every prime. For existence, clear denominators and remove common fourth and sixth powers. For uniqueness, comparison of the $xy$, $y$ and $x^2$ terms in a Weierstrass change of variables eliminates the shear and the translations. The remaining scaling multiplies the coefficients by $u^4$ and $u^6$. Between two short-primitive pairs every valuation of $u$ vanishes, so $u=\pm1$.

Let $\cE$ consist of all these curves and let $\Esf$ consist of those for which $\Delta(E)$ is squarefree. Squarefreeness of $\Delta(E)$ implies short primitivity. The condition concerns the reduced discriminant $\Delta(E)$, not the discriminant $16\Delta(E)$ of the equation or the minimal discriminant of the curve. For $F\in\{\cE,\Esf\}$ and $\delta\in\{+1,-1\}$ put
\[
 F_X^\delta\coloneqq\{E\in F:\Ht(E)<X,\ \delta\Delta(E)>0\}.
\]
The leading coefficient of the curve count is $c_{\delta,F}$, where
\begin{equation}\label{eq:density}
\begin{gathered}
 (f_+,f_-)\coloneqq(1/5,4/5),\qquad
 c_{\delta,F}\coloneqq\frac{4f_\delta\eta_{F}}{4^{1/3}\sqrt{27}},\\
 \eta_{\cE}\coloneqq\zeta(10)^{-1},\qquad
 \eta_{\Esf}\coloneqq\frac12\cdot\frac23\prod_{p>3}(1-2p^{-2}+p^{-3}).
\end{gathered}
\end{equation}
Here $f_\delta$ is the fraction of the height box of sign $\delta$ and $\eta_{F}$ is the density of the local conditions. Lemma~\ref{lem:den} gives these counts with the required error terms.

Write $F_X^{\pm}\coloneqq F_X^+\cup F_X^-$ for the curves of either sign, and $c_{\pm,F}\coloneqq c_{+,F}+c_{-,F}$.

\begin{theorem}\label{thm:main}
Let $F\in\{\cE,\Esf\}$ and $\delta\in\{+,-,\pm\}$. There is a negative constant $\kappa_{\delta,F}$ such that for every $\eps>0$, as $X\to\infty$,
\begin{equation}\label{eq:mean}
 \frac{1}{\#F_X^{\delta}}\sum_{E\in F_X^\delta}s_2(E)=3+\kappa_{\delta,F}X^{-1/12}+O_\eps(X^{-1/12-1/3804+\eps}).
\end{equation}
Equivalently, with $C^{(2)}_{\delta,F}\coloneqq c_{\delta,F}\kappa_{\delta,F}$,
\begin{equation}\label{eq:sum}
 \sum_{E\in F_X^\delta}s_2(E)=3\#F_X^{\delta}+C^{(2)}_{\delta,F}X^{3/4}+O_\eps(X^{3/4-1/3804+\eps}).
\end{equation}
Theorem~\ref{thm:formula} gives the six coefficients $\kappa_{\delta,F}$ exactly, and Table~\ref{tab:kappa} gives their values.
\end{theorem}

\begin{table}[ht]
\caption{The coefficients $\kappa_{\delta,F}$ of $X^{-1/12}$ in Theorem~\ref{thm:main}. Each entry is a rigorous enclosure, given by its center and radius.}\label{tab:kappa}
\centering\small
\begin{tabular}{l|ccc}
 & $\delta=+$ & $\delta=-$ & $\delta=\pm$\\\hline
all curves, $\cE$ & $-2.31\pm0.09$ & $-2.53\pm0.08$ & $-2.48\pm0.08$\\
 squarefree $\Delta(E)$, $\Esf$ & $-1.97557705\pm2\cdot10^{-8}$ & $-2.18147326\pm2\cdot10^{-8}$ & $-2.14029402\pm2\cdot10^{-8}$
\end{tabular}
\end{table}

\subsection{The exact coefficients}
The formula for $\kappa_{\delta,F}$ involves a lattice of binary quartic forms, local densities on it and a real measure. Let $W$ be the space of binary quartic forms
\[
 f(x,y)=ax^4+bx^3y+cx^2y^2+dxy^3+ey^4,
\]
with the ordinary coefficient lattice $W(\Z)$, and use the invariants, discriminant and height
\begin{equation}\label{eq:invariants}
\begin{aligned}
 I&\coloneqq12ae-3bd+c^2,& J&\coloneqq72ace+9bcd-27ad^2-27eb^2-2c^3,\\
 \Delta(f)&\coloneqq(4I^3-J^2)/27,& \Ht(f)&\coloneqq\max(|I|^3,J^2/4).
\end{aligned}
\end{equation}
We write $\Delta(I,J)$ and $\Ht(I,J)$ for the same expressions in the invariants. The pair attached to an integral form in the descent is
\[
 (A,B)=(-I/48,-J/1728).
\]
On this fiber $\Delta(f)=2^{12}\Delta(E_{A,B})$ and $\Ht(f)=\theta\Ht(E_{A,B})$, where $\theta\coloneqq 2^{12}(27/4)=27648$. Thus even the squarefree condition on the curve permits a large square factor in the quartic discriminant.

The group $\operatorname{GL}_2$ acts on $W$ by the twisted action $(gf)(x,y)=f((x,y)g)/\det(g)^2$, which factors through $G\coloneqq\PGL_2$. Over a field we call $f$ soluble if $z^2=f(x,y)$ has a solution with $(x,y)\ne(0,0)$, allowing $z=0$. Write $\ell_p$ for the indicator of solubility over $\Q_p$ and $K_p\coloneqq G(\Z_p)$. For a nonsingular form $f\in W(\Z_p)$ define
\begin{equation}\label{eq:mass}
 m_p(f)\coloneqq\#\bigl(K_p\backslash\{g\in G(\Q_p):gf\in W(\Z_p)\}\bigr).
\end{equation}
We restrict $\ell_p/m_p$ to integral scaled pairs $(-I/48,-J/1728)$ to obtain $M_p$. For $F\in\{\cE,\Esf\}$ the local weight $\psi_{F,p}$ is the restriction of $M_p$ to the scaled pairs of the curves in $F$, that is, to short-primitive pairs for $\cE$ and to $v_p(\Delta(E_{A,B}))\le1$ for $\Esf$. Put $\psi_F\coloneqq\prod_p\psi_{F,p}$. All weights are zero off the nonsingular integral locus.

We normalize additive Haar measure to give $\Z_p$ mass one. For a weight $S_p$ on $W(\Z_p)$ and $a\in\Z_p$, the density at leading coefficient $a$ is
\[
 \nu_a(S_p)\coloneqq\int_{\Z_p^4}S_p(a,b,c,d,e)\dd b\dd c\dd d\dd e.
\]
We put $\nu_a(\psi_F)\coloneqq\prod_p\nu_a(\psi_{F,p})$ for a nonzero integer $a$, and define the two signed Dirichlet series by
\begin{equation}\label{eq:slices}
 D^{\sigma}(\psi_{F},s)\coloneqq\sum_{n\ge1} \frac{\nu_{\sigma n}(\psi_{F})}{n^{s}}\qquad(\Re s>1).
\end{equation}
The sign $\sigma\in\{+1,-1\}$ refers to $a$, independently of the discriminant sign $\delta$. We write $D^{\sigma}(\psi_{F})\coloneqq D^{\sigma}(\psi_{F},1/2)$ for the value of the continuation.

At the real place let $E^{I,J}$ be the curve $y^2=P_{I,J}(x)$, where $P_{I,J}(x)\coloneqq x^3-Ix/3-J/27$. We use its period and the integral of the periods over the height sublevel set
\begin{equation}\label{eq:period}
\begin{aligned}
 \Omega(E^{I,J})&\coloneqq\int_{P_{I,J}(x)>0}\frac{\dif x}{\sqrt{P_{I,J}(x)}},\\
 C^{\delta}_{3/4}&\coloneqq\int_{\Ht(I,J)<1,\ \delta\Delta(I,J)>0}\bigl(\Omega(E^{I,J})+\Omega(E^{I,-J})\bigr)\dd I\dd J .
\end{aligned}
\end{equation}
Thus $\Omega(E^{I,J})$ is the integral of $|\dif x/(2y)|$ over all real points of $E^{I,J}$, counting both sheets and every real component.

\begin{theorem}\label{thm:formula}
For $F\in\{\cE,\Esf\}$ put $\omega\coloneqq5\cdot2^{7/6}3^{3/4}$. The coefficients in Theorem~\ref{thm:main} are
\begin{equation}\label{eq:constants}
\begin{gathered}
 \kappa_{+,F}=\frac{2\omega C^{+}_{3/4}}{\eta_F}\bigl(2D^{+}(\psi_{F})+D^{-}(\psi_{F})\bigr),\qquad
 \kappa_{-,F}=\frac{\omega C^{-}_{3/4}}{\eta_F}\bigl(D^{+}(\psi_{F})+D^{-}(\psi_{F})\bigr),\\
 \kappa_{\pm,F}=\tfrac15\kappa_{+,F}+\tfrac45\kappa_{-,F}.
\end{gathered}
\end{equation}
The real factors are $C^{+}_{3/4}=128/5$ and $C^{-}_{3/4}=72.38124227728538122341\ldots$.
\end{theorem}

We derive \eqref{eq:constants} in Proposition~\ref{prop:conversion}. Lemmas~\ref{lem:positive} and \ref{lem:negative} give the real factors, $C^-_{3/4}$ to within $10^{-28}$ and as two one-dimensional boundary integrals in \eqref{eq:boundary}. The central values $D^\sigma(\psi_F)$ are described in the next subsection and enclosed in Theorem~\ref{thm:compare}.

\subsection{The arithmetic of the leading coefficient}
In the squarefree family only the prime $2$ distinguishes unit square classes of the leading coefficient. Write $\chi_d$ for the quadratic character of fundamental discriminant $d$, and set $\mathcal X_2\coloneqq\{\chi_0,\chi_{-4},\chi_8,\chi_{-8}\}$ with $\chi_0$ trivial. The notation $L^{(2)}$ means that the Euler factor at $2$ is omitted.

\begin{proposition}\label{prop:headlineS}
The two series $D^{\sigma}(\psi_{\Esf},s)$ continue meromorphically to $\Re s>0$. At the center,
\[
 D^{\sigma}(\psi_{\Esf})=\frac{1}{16384}\sum_{\chi\in\mathcal X_2}
 w_\chi\chi(\sigma)L^{(2)}(1/2,\chi)\prod_{p\ge3}\mathcal R_p(\chi(p)),
\]
where the weights in the indicated order are $37+11\sqrt2,7,2,2$. With $Q=1/p$ and $P=1-Q$, the correction factors are $\mathcal R_p(z)=r_p(z/\sqrt p)$, where
\[
 r_p(t)=\begin{cases}
 QP(1-Qt)&p=3,\\
 P+QP^3-Q^2Pt-QP^2t^2&p>3.
 \end{cases}
\]
In particular $D^{+}(\psi_{\Esf})>D^{-}(\psi_{\Esf})$.
\end{proposition}

This is Lemma~\ref{lem:square}. The difference of the two signed values comes entirely from $\chi_{-4}$ and $\chi_{-8}$. These characters cancel in the negative-discriminant coefficient in \eqref{eq:constants} but contribute to the positive-discriminant coefficient.

In the full family the unit part of $a$ matters at the odd primes as well. A finite set $T$ of odd primes specifies the Legendre symbols that occur in a character. Write $n_T\coloneqq\prod_{p\in T}p$, so that $n_\varnothing=1$.

\begin{proposition}\label{prop:headlineW}
The series $D^{\sigma}(\psi_{\cE},s)$ continue meromorphically to $\Re s>0$. Each central value is an absolutely convergent sum of terms indexed by $T$ and $\rho\in\mathcal X_2$, of the form
\[
 \chi(\sigma)L(1/2,\chi)\,\Pi(T,\rho),\qquad
 \chi=\rho\prod_{p\in T}\Leg p.
\]
Here $\Pi(T,\rho)$ is the product multiplying $\chi(\sigma)L(1/2,\chi)$ in \eqref{eq:expansion}, independent of $\sigma$. At each prime short primitivity multiplies the central local integral for integral scaled pairs by $1-p^{-9}$. The sum of the absolute values of the terms with $n_T>Y_0$ is $O_\eps(Y_0^{-1+\eps})$ for $Y_0\ge1$ and every $\eps>0$.
\end{proposition}

The expansion and the local identity are Lemmas~\ref{lem:expansion} and \ref{lem:subtract}, and Lemma~\ref{lem:grh} gives the estimate for large conductors. The elementary bound of Lemma~\ref{lem:theta} gives $O_\eps(Y_0^{-3/4+\eps})$, which suffices for the numerical enclosures.

\subsection{The two signs in the squarefree family}
The squarefree coefficients in Table~\ref{tab:kappa} are separated by their enclosures, so the two signs of the discriminant are ordered.

\begin{corollary}\label{cor:ordering}
For all sufficiently large $X$, the mean of $s_2(E)$ on $\Esf_X^-$ is strictly smaller than its mean on $\Esf_X^+$.
\end{corollary}
\begin{proof}
By Table~\ref{tab:kappa}, $\kappa_{-,\Esf}<\kappa_{+,\Esf}$. Subtracting the two instances of \eqref{eq:mean} with $0<\eps<1/3804$ proves the claim.
\end{proof}

\subsection{Method of proof}
The main term counts integral quartics by volume. In the secondary term one coordinate, the leading coefficient $a$, remains discrete. At a fixed nonzero integer $a$, the other four coefficients have a density at every prime, and the secondary term is a Dirichlet series in $|a|$ evaluated at its central point $1/2$. At this point the real moment has density $|a|^{-1/2}$, and each half of the real integral must be paired with the series for the same sign of $a$. The secondary constant is built from the central values $D^\sigma(\psi_F)$ of this series, whose coefficients $\nu_{\sigma n}(\psi_F)$ are products of local densities, and the series has an Euler product when the local weights are balanced, that is, invariant under multiplication of $a$ by units. Otherwise it splits into pieces twisted by characters of $a$, four for squarefree reduced discriminant and infinitely many for the full family, whose values are $L(1/2,\chi)$, for $\chi$ trivial or quadratic, times convergent Euler products.

The real types of quartic forms explain the coefficients in \eqref{eq:constants}. A form with real roots contributes one period for each leading sign after integration over the invariant box, whereas a positive definite form contributes one period for the positive sign alone. For positive discriminant both types occur with the same stabilizer order, which gives the weights $2:1$. For negative discriminant only the type with two real roots occurs, which gives equal weights.

At a finite prime we count the transformations to integral forms, not merely the integral representatives, and divide by their number. This gives each soluble orbit its correct mass. Over a finite field, uniformly random equations induce the mass distribution on twists \cite[Theorems 1.1(ii) and 3.1]{AM}, and the weight $1/m_p$ plays the same role over $\Q_p$. For squarefree reduced discriminant at an odd prime, this principle gives the local factor from the mean numbers of rational zeros of forms modulo $p$, which can also be computed from the splitting-type densities of \cite[Lemma A.1]{ST}.

 In the squarefree family the conditions at $2$ on the scaled invariants leave a density that is periodic modulo $128$ but depends on the odd part of $a$. In the full family we average the central kernel over projective directions. The resulting function is invariant under rational changes of variables over $\Q_p$, so common scalings of the invariant pair can be removed without dividing forms by squares, an operation that does not preserve the lattice. For this reason the exponent for primitivity is $9$ in the secondary term and $10$ in the main term.

\subsection{Relation to previous work}
Bhargava and Shankar parametrized Selmer elements by everywhere soluble orbits of binary quartic forms and passed from counts of forms to first moments \cite[\S3]{BS}. For the secondary term we use the sharp count of binary quartic forms of Shankar and Taniguchi \cite[Theorem 8.1]{ST} at quartic height, before their evaluation of the signed moments and their passage to curve height, and we retain their saving $1/3804$ with the loss of $\eps$. The passage to elliptic curves here uses the relation $\Ht(f)=27648\,\Ht(E)$ on the integral descent fiber
 and the separate angular integrals of Lemma~\ref{lem:vol}.

The Riemann hypothesis for Dirichlet $L$-functions \cite{Alpoge,Sernau,ERH} enters only in Lemma~\ref{lem:grh}, and hence only in the last assertion of Proposition~\ref{prop:headlineW}. There we apply Chandee's bound on the critical line \cite[Corollary 1.1]{Chandee} to the primitive quadratic characters of Proposition~\ref{prop:headlineW}. The cutoff in the conductor measures the accuracy of an expansion of a constant and is independent of the height cutoff in the average.

Section~\ref{sec:orbits} relates the Selmer sum to integral orbits and counts the curves. Section~\ref{sec:sq} computes the local weights for squarefree reduced discriminant, and Section~\ref{sec:count} applies the sharp count of quartic forms and passes to elliptic curves. Section~\ref{sec:full} gives the character expansion for the full family and proves the numerical enclosures, Section~\ref{sec:grh} treats the terms of large conductor, and Section~\ref{sec:data} compares the coefficients with the Selmer groups of the curves of small height. Appendix~\ref{sec:period} evaluates the real factors and Appendix~\ref{sec:code} gives the finite calculations.

\section{Integral orbits and the number of curves}\label{sec:orbits}
We count nonidentity Selmer elements by weighting the integral binary quartics in each rational orbit, and we count the curves themselves to the precision needed for the second term. In \eqref{eq:mass} we count transformations to integral forms modulo left integral multiplication, rather than integral forms, so that the multiplicities from stabilizers are included. The resulting weights sum to one on each orbit with trivial rational stabilizer.

Throughout, $p$ denotes a rational prime, $v=v_p$ is the valuation with $v(p)=1$ and $v(0)=+\infty$, and $|p|_p=p^{-1}$. Theorem and equation numbers in \cite{BS,ST} refer to the arXiv versions listed in the bibliography.

\subsection{Integral representatives}
We work locally with $R\coloneqq\Z_p$ and $\pi_p\coloneqq p$, writing $m$ and $\ell$ for $m_p$ and $\ell_p$ when the prime is fixed. In the following lemma the invariant fiber is nonsingular and has
\[
 (I,J)=(-48A_0,-1728B_0),\qquad A_0,B_0\in R.
\]

\begin{lemma}\label{lem:local}
Every soluble $G(\Q_p)$-orbit on this fiber contains an integral form. For any nonsingular integral form $f$ one has
\begin{equation}\label{eq:transport}
 m_p=1+\sum_{j\ge1}C_j,\qquad
 C_j=\#\{t\bmod p^j:p^{2j}\mid g(t),\ p^j\mid g'(t)\},
\end{equation}
where we add the counts in the two disjoint charts $g(t)=f(1,t)$ for $t\in R$ and $g(t)=f(t,1)$ for $t\in pR$. A direction satisfying both congruences at depth $j$ satisfies them on reduction to every smaller positive depth, and $2j\le v(\Delta)$. For Haar measure giving $K_p$ mass one, the orbital integral of $\ind_{W(R)}/m_p$ is one on every nonsingular orbit meeting $W(R)$.
\end{lemma}

\begin{proof}
A soluble nonsingular form represents a nonzero square over $\Q_p$. Indeed, if the given point is a branch point, a dehomogenization has a simple root there. By the local inverse function theorem its image contains a neighborhood of zero. Equivalently, we may subtract a sufficiently small nonzero square and apply Hensel's lemma. Choose a vector on which $f$ takes the value $z^2\ne0$ as the first row of a matrix and choose the second row to make its determinant $z$. The twisted transform is then monic. After translating $x$ by a multiple of $y$ to eliminate the cubic term, write the next two coefficients as $-6r$ and $8s$. The equation for $I$ gives the constant coefficient $-3r^2-4A_0$, and the equation for $J$ becomes
\[
 1728(r^3+A_0r-s^2)=-1728B_0.
\]
Thus the dehomogenized form and the relation on its parameters are
\[
 P(x)=x^4-6rx^2+8sx-3r^2-4A_0,\qquad s^2=r^3+A_0r+B_0.
\]
If $r\in R$, then $s\in R$ as well. Otherwise $r^3$ has strictly smallest valuation on the right, so $v(r)=-2k_0$ and $v(s)=-3k_0$ for some integer $k_0>0$. Put
\[
 t\coloneqq s/r,\qquad u\coloneqq t^2-r=A_0/r+B_0/r^2.
\]
We have $v(t)=-k_0$ and $v(u)\ge2k_0$. On expanding about $t$ we obtain
\[
 P(x+t)=x^4+4tx^3+6ux^2+4tu x+4B_0/r+u^2,
\]
since the constant term is $4ru+u^2-4A_0$. The coefficients of the twisted transform $\pi_p^{-2k_0}P(\pi_p^{k_0}x+t)$ are therefore
\[
 \bigl(\pi_p^{2k_0},4\pi_p^{k_0}t,6u,4\pi_p^{-k_0}tu,
       \pi_p^{-2k_0}(4B_0/r+u^2)\bigr).
\]
The valuation bounds make all five coefficients integral.

To count the transformations, scale each matrix to have primitive integral entries. By elementary divisors its row lattice is either $R^2$, at depth zero, or
\[
 R\mathbf v+p^jR^2,\qquad j>0,
\]
where $\mathbf v$ generates a primitive line modulo $p^j$. Two bases of the same lattice differ by left multiplication by an integral invertible matrix. For a line in the first chart take $\mathbf v=(1,t)$ and $\mathbf w=(0,1)$, and in the second take $\mathbf v=(t,1)$ and $\mathbf w=(1,0)$. The first two coefficients of
\[
 p^{-2j}f(x\mathbf v+p^jy\mathbf w)
\]
are $p^{-2j}g(t)$ and $p^{-j}g'(t)$, while the other three are integral. This proves \eqref{eq:transport}. Taylor expansion at $t$ shows that the two conditions together are independent of its lift modulo $p^j$ and persist at every smaller depth. In the basis $(\mathbf v,\mathbf w)$ the first two coefficients of $f$ are divisible by $p^{2j}$ and $p^j$, respectively. The discriminant polynomial belongs to $(a,b^2)$, since at $a=0$ the form is a linear factor times a cubic and the resultant enters its discriminant squared. Invariance of $\Delta$ now gives $2j\le v(\Delta)$.

For an integral image $f'=gf$, the transformations giving its $K_p$-orbit form the double coset $K_pgG(\Q_p)_f$. The number of left $K_p$-cosets in it is
\[
 \frac{|G(\Q_p)_{f'}|}{|K_{p,f'}|},\qquad K_{p,f'}\coloneqq K_p\cap G(\Q_p)_{f'}.
\]
Right translation identifies the sets of transformations to integral forms for any two representatives of a field orbit. In particular $m_p$ is constant on the integral representatives. The entire set of transformations is a union of $m_p$ cosets, each of measure one, so integrating $\ind_{W(R)}/m_p$ over the group gives one.
\end{proof}

\subsection{The contribution of a rational orbit}
We distinguish four real types $0,1,2^+,2^-$, according as the form has four real roots, two real roots, is positive definite, or is negative definite. The soluble types for the two discriminant signs are
\[
 \mathcal I_+\coloneqq\{0,2^+\},\qquad \mathcal I_-\coloneqq\{1\}.
\]
Let $N^{(i)}(\psi_F,Z)$ be the sum of $\psi_F$ over $G(\Z)$-orbits of irreducible forms in $W(\Z)$ of type $i$ and height $\Ht(f)<Z$ with trivial rational projective stabilizer, counting each orbit once.

\begin{lemma}\label{lem:generic}
For either family and either discriminant sign,
\begin{equation}\label{eq:generic}
 \sum_{E\in F_X^\delta}(s_2(E)-1)=\sum_{i\in\mathcal I_\delta}N^{(i)}(\psi_F,\theta X)+O_\eps(X^{2/3+\eps}).
\end{equation}
\end{lemma}

\begin{proof}
On the fiber $(I,J)=(-48A,-1728B)$ we have
\[
 \Delta(f)=2^{12}\Delta(E_{A,B}),\qquad \Ht(f)=\theta\Ht(E_{A,B}),\qquad
 (-I/3,-J/27)=(16A,64B).
\]
Thus the curve used in descent is $E_{A,B}$ scaled by $2$, an isomorphism preserving the Kummer quotient. For a nonsingular curve over a field $k$ of characteristic zero, the descent parametrization \cite[Theorem 3.2]{BS}, \cite[Theorem 3.1]{ST} identifies the soluble $G(k)$-orbits with $E(k)/2E(k)$ and their stabilizers with $E(k)[2]$. Over $\Q$ the everywhere soluble rational orbits correspond to Selmer elements \cite[Theorem 3.5]{BS}, \cite[Theorem 3.2]{ST}, with the identity represented by the orbit having a rational linear factor.

We compute the multiplicity of an everywhere soluble rational orbit by fixing a rational representative. At each prime choose a local row lattice up to homothety giving an integral image. Such lattices exist by Lemma~\ref{lem:local}, and outside the primes dividing the denominators or discriminant the only choice is the standard lattice up to homothety. Normalize the lattices to be standard almost everywhere. Their simultaneous intersection with the diagonal $\Q^2$ lies between $n\Z^2$ and $n^{-1}\Z^2$ for some positive integer $n$. By the Chinese remainder theorem it has the prescribed completions, as follows by taking the intersection modulo $n\Z^2$ in $n^{-1}\Z^2$. A basis therefore gives a rational matrix realizing the tuple. Any change of local homotheties, standard almost everywhere, is realized by a single rational scalar with the specified valuations. Since bases of a global lattice differ by an integral change of basis, the tuples correspond exactly to the left $G(\Z)$-cosets of transformations to integral forms.

Two such cosets give the same integral orbit precisely when they differ by the right action of the rational stabilizer. By orbit-stabilizer, the proportion of the $\prod_p m_p$ cosets giving the orbit of an integral image $f$ is
\[
 \frac{|E(\Q)[2]|}{|G(\Z)_f|\prod_p m_p}.
\]
These proportions sum to one. If $E(\Q)[2]$ is trivial, each proportion is exactly the weight $\psi_F(f)$ on the given fiber. Moreover, a form in a nonidentity orbit is then irreducible. Indeed, in the absence of a rational linear factor, a factorization would give a Galois-invariant partition of the roots into two pairs. The three partitions correspond to the three nonzero two-torsion points by taking differences of branch points on the double cover. Over the algebraic closure, choosing one branch point as origin identifies the four branch points with the two-torsion group, so the two pairs in any partition give the same difference. A fixed partition would thus give nonzero rational two-torsion. Over $\R$ a real root or a positive value suffices for solubility, whereas a negative definite form is insoluble. This accounts for exactly the indicated types and gives total weight one for each nonidentity element on these curves.

On a curve with $E(\Q)[2]\ne0$, each nonidentity Selmer element has at least one integral orbit, distinct for distinct elements, with nontrivial rational stabilizer. None occurs in $N^{(i)}$. By \cite[Lemma 4.5]{ST} there are $O_\eps(X^{2/3+\eps})$ nonsingular orbits with nontrivial rational stabilizer and height below $\theta X$. This bounds the total exceptional contribution, with no bound needed for the Selmer group of an individual curve.
\end{proof}

\subsection{Counting the short pairs}
We count the short pairs of each sign and compute their local densities. The squarefree sieve requires a bound for all large squarefree $d$ with $d^2\mid \Delta(E)$, composite $d$ included, since a single pair may occur many times in the sieve remainder.

\begin{lemma}\label{lem:den}
For either discriminant sign we have
\[
 \#\cE_X^{\delta}=c_{\delta,\cE}X^{5/6}+O(X^{1/2}),\qquad
 \#\Esf_X^{\delta}=c_{\delta,\Esf}X^{5/6}+O_\eps(X^{2/3+\eps}).
\]
In fact, among all integral pairs of height below $X$ with $\Delta(E_{A,B})\ne0$, the number of incidences with squarefree $d>X^{1/6}$ satisfying $d^2\mid \Delta(E_{A,B})$ is $O_\eps(X^{2/3+\eps})$.
\end{lemma}

\begin{proof}
The height box has side lengths $2(X/4)^{1/3}$ and $2(X/27)^{1/2}$. After rescaling both coordinates to $(-1,1)$, the fraction of its area with positive discriminant is
\[
 \frac12\int_0^1u^{3/2}\dd u=\frac15.
\]
The same integral gives the sign fractions $f_\delta$ in the invariant rectangle. For any specified pair of residues modulo $l$, the number of points of the given sign is the corresponding area divided by $l^2$, with error $O(1+X^{1/2}/l)$. Indeed, the grid cells meeting the boundary lie along the sides of the box and the two monotone graphs of $\Delta(E_{A,B})=0$.

For $\cE$ we remove the common scalings $(A,B)=(t^4A',t^6B')$ by M\"obius inversion. The count is the sum of the unrestricted counts at $X/t^{12}$ with weights $\mu(t)$ for $t\le X^{1/12}$. The grid errors sum to $O(X^{1/2})$, and extending the area series $\sum_t\mu(t)t^{-10}$ to infinity changes the main term by $O(X^{1/12})$. This gives the density $\eta_{\cE}$.

For $\Esf$ the forbidden conditions at $2$ and $3$ are respectively $2\mid B$ and $3\mid A$, of densities $1/2$ and $1/3$. For $p>3$ the points of $\Delta(E_{A,B})=0$ modulo $p$ are precisely
\[
 (A,B)=(-3u^2,2u^3),\qquad u\in\mathbb F_p.
\]
Away from the origin we recover $u$ as $-3B/(2A)$, which proves both injectivity and exhaustiveness. Each of the $p-1$ smooth points has $p$ lifts to a zero modulo $p^2$, and all $p^2$ lifts of the origin are zeros. Consequently the fraction allowed at $p$ is $1-2p^{-2}+p^{-3}$. Write $\eta_{F,p}$ for the local allowed fraction, so that $\eta_{\cE,p}=1-p^{-10}$ and $\prod_p\eta_{\Esf,p}=\eta_{\Esf}$.

For squarefree $d$ the Chinese remainder theorem now gives $O_\eps(d^{2+\eps})$ pairs of residue classes modulo $d^2$ with $d^2\mid \Delta(E_{A,B})$. Truncating M\"obius inversion at $L\coloneqq X^{1/6}$, we obtain a total grid error
\[
 \ll_\eps\sum_{d\le L}d^{2+\eps}(1+X^{1/2}/d^2)
 \ll_\eps L^{3+\eps}+X^{1/2}L^{1+\eps}.
\]
Extending the area series to the full product introduces an error $O_\eps(X^{5/6}L^{-1+\eps})$. Both errors are $O_\eps(X^{2/3+\eps})$.

It remains to bound the omitted incidences. We may ignore the sign of $\Delta(E_{A,B})$ but retain $\Delta(E_{A,B})\ne0$. Let $\omega(n)$ and $\tau(n)$ denote the numbers of distinct prime factors and positive divisors of $n$, respectively. We use $\tau(n)\ll_\eps n^\eps$, which follows by bounding $e+1$ by $p^{\eps e}$ for sufficiently large primes and allowing a bounded factor at each remaining prime. Thus pairs with $A=0$ contribute $O_\eps(X^{1/2+\eps})$ even with divisor multiplicity.

For $L\le d\le X^{1/3}$ squarefree and $A\ne0$ fixed, the number of possible classes of $B$ modulo $d^2$ is $\ll 2^{\omega(d)}\gcd(A,d)$. At $p>3$ dividing $d$, if $p\mid A$ we need $p\mid B$, giving $p$ classes modulo $p^2$. Otherwise the quadratic congruence has at most two roots, each simple modulo $p$. The primes $2$ and $3$ affect only the implied constant. Summing over divisors of $d$ gives
\[
 \sum_{0<|A|\ll X^{1/3}}\gcd(A,d)\ll X^{1/3}\tau(d).
\]
Since each class contains $O(1+X^{1/2}/d^2)$ possible values of $B$, the contribution in this range is
\[
 \ll_\eps X^{1/3+\eps}\sum_{L\le d\le X^{1/3}}(1+X^{1/2}/d^2)
 \ll_\eps X^{2/3+\eps}.
\]

For $d>X^{1/3}$ put $k\coloneqq \Delta(E_{A,B})/d^2$, so $0<|k|\le2X^{1/3}$. At fixed $(A,k)$ we claim that only $O_\eps(X^\eps)$ solutions in the allowed range satisfy
\[
 (27B)^2+27kd^2=-108A^3.
\]
If $-27k$ is a square, we factor the left side and count signed divisors of the nonzero right side. Otherwise the algebraic integer $27B+d\sqrt{-27k}$ in the corresponding quadratic field has norm $-108A^3$. Its principal ideal therefore divides $(-108A^3)$. By unique ideal factorization there are at most $\tau(108|A|^3)^4$ such ideals, since at most two primes lie above each rational prime and their ramification indices are at most two.

Generators of a fixed ideal differ by units. Both conjugates have magnitude $O(\sqrt X)$ by the height bound and $|k|d^2=|\Delta(E_{A,B})|\le2X$, and hence magnitude $\gg X^{-1/2}$ by the nonzero integral norm. In an imaginary quadratic field there are at most six units by the integral trace condition. In a real quadratic field, a unit of absolute value greater than one has absolute value at least $(1+\sqrt5)/2$, since its trace is integral and its norm is $\pm1$. Thus distinct logarithms of generator magnitudes at one embedding are uniformly separated, and at most two generators have a given magnitude. Only $O(1+\log X)$ generators per ideal can occur. This proves the claim uniformly in the field. Summing over the $O(X^{2/3})$ pairs $(A,k)$ proves the incidence bound and completes the sieve.
\end{proof}

\section{Squarefree reduced discriminant}\label{sec:sq}
We compute the slices for squarefree reduced discriminant from two local conditions. The first, which we call the raw condition, is $v_p(\Delta(f))\le1$ on the integral quartic. The second requires an integral scaled pair with $v_p(\Delta(E_{A,B}))\le1$. The conditions agree for $p>3$, but the second is more restrictive at three and disjoint from the first at two. Throughout the local calculations put $Q\coloneqq1/p$, $P\coloneqq1-Q$ and $n\coloneqq v_p(a)$.

\begin{lemma}\label{lem:raw}
At an odd prime the raw condition implies $\ell_p=m_p=1$, and for fixed $a$ the measure of the set of $(b,c,d,e)\in\Z_p^4$ satisfying it is
\[
 \begin{cases}
 P+QP^3 & n=0,\\
 P^2+QP^3+\ind_{n=1}QP^2 & n\ge1.
 \end{cases}
\]

For $p>3$ these same measures give $\nu_{a}(\psi_{\Esf,p})$. At three the conditions are $3\mid c$ and $3\nmid4ae-bd$, giving $\nu_{a}(\psi_{\Esf,3})=P/3$ for $n=0$ and $P^2/3$ otherwise. At two the invariant conditions are $16\mid I$ and $v_2(J)=6$, and on this set the weight is $\ell_2/m_2$.
\end{lemma}

\begin{proof}
The twisted action preserves the discriminant. By the discriminant product formula at $e=0$, the discriminant belongs to the ideal $(e,d^2)$. By elementary divisors, a transformation outside the identity compact coset taking $f$ to an integral form requires, in some integral basis, $e\in p^{2j}R$ and $d\in p^jR$ for some $j>0$. This would imply $p^2\mid\Delta$. Hence $m_p=1$ under the raw condition, as also follows from Lemma~\ref{lem:local}.

At odd $p$ the only possible nonseparable reduction on the raw condition has one geometric double root and two simple roots. To see this, first exclude the zero reduction by homogeneity. A quartic with a repeated root has at most three distinct roots, so among the $p+1\ge4$ residue directions we can choose a nonroot as infinity. Unless there is just one double root and two simple roots, the resulting polynomial and its derivative have greatest common divisor of degree at least two, also in characteristic three. The Sylvester matrix then has corank at least two modulo $p$, so its determinant is divisible by $p^2$. The leading coefficient is a unit, and the same divisibility holds for the discriminant.

A unique double root is rational over the residue field. Move it to zero, so the reduction is $x^2\varrho(x)$ with $\varrho$ separable and $\varrho(0)\ne0$. On adding a constant to $x^2\varrho(x)$ and expanding the discriminant, its derivative in the constant coefficient at zero is
\[
 -4\varrho(0)^3\operatorname{disc}\varrho.
\]
The identity uses the homogeneous quadratic discriminant if $\varrho$ has a simple root at infinity. This derivative is a unit. Since $p\mid d$ and $\Delta\in(e,d^2)$, the raw condition holds precisely when $v_p(e)=1$, that is, when the value of $f$ at a primitive lift of the double root has valuation one. This test is independent of the lift because the derivative vanishes modulo $p$ there.

Both possible reductions, the separable quartic and the quartic with just one double root and two simple roots, are nonzero and are not scalar multiples of squares. Over the finite field of odd characteristic, \cite[Lemma 2.11(iii)]{FS} gives a smooth rational point on the double cover. It lifts in a local chart by the simple-root criterion. This proves solubility, so the raw weight is the indicator of its support.

It remains to compute the measure. Write $\nu_n$ for the measure in the statement at $v_p(a)=n<\infty$. It depends only on $n$, since the raw condition is invariant under multiplication of $f$ by units, and it depends only on $f$ modulo $p^2$, so the slice at $a=0$ equals the slice at $a=p^2$. The shell $v_p(a)=n$ has mass $PQ^n$, so for $0\le t<1$
\[
 P\sum_{n\ge0}\nu_nt^n=\int_{v_p(\Delta)\le1}(t/Q)^{v_p(a)}\dd f.
\]
The raw condition is invariant under $K_p$, which preserves Haar measure. By transitivity the first row of a Haar-random element of $K_p$ is a uniform direction $x\in\mathbb P^1(\Z_p)$, and the leading coefficient of the transformed form has valuation $v_p(f(x))$. We may therefore replace $(t/Q)^{v_p(a)}$ by its average over $x$. Directions outside the residue disks of the rational zeros of $\bar f$ contribute one, and each disk has probability $1/(p+1)=Q/(1+Q)$. On the disk of a simple zero, $f(x)$ is a unit times a local parameter, so $v_p(f(x))=i$ with probability $PQ^{i-1}$ for $i\ge1$, and the average there is $g\coloneqq Pt/(Q(1-t))$. On the disk of the double zero $v_p(f(x))=1$ by the valuation test above, and the average there is $t/Q$. If $\bar f$ has $N_1$ rational simple zeros and $N_2\in\{0,1\}$ double zeros, the average over all directions is therefore
\[
 1+\frac{Q}{1+Q}\bigl(N_1(g-1)+N_2(t/Q-1)\bigr).
\]

We average $N_1$ and $N_2$ over the reductions, writing $q=p$. A separable reduction is a nonzero scalar times a reduced effective divisor of degree four on $\mathbb P^1_{\mathbb F_q}$, its rational zeros are the rational points of the divisor, and by \cite[Proposition 6.5(i)]{AM} there are $q^4-q^2$ such divisors, with mean number of rational points one. These forms have measure $(q-1)(q^4-q^2)q^{-5}=P^2(1+Q)$, and on them $N_1$ has mean one and $N_2=0$. A reduction with one double zero is a scalar times the square of a rational point times a reduced divisor of degree two avoiding that point. In a coordinate with the double zero at infinity, the divisors are the $q^2-q$ monic squarefree quadratics \cite[proof of Proposition 6.5(i)]{AM}. They form one geometric orbit of the substitutions $h(x)\mapsto\lambda^{-2}h(\lambda x+\mu)$, and the stabilizer of $x^2-1$ is $\{x\mapsto\pm x\}$, which exchanges its two zeros, so by \cite[Theorem 1.1(ii)]{AM} their mean number of rational zeros is one. The valuation test has probability $P$, by the next digit of the constant coefficient when the double zero is at $0$, so these forms have measure $(q-1)(q+1)(q^2-q)q^{-5}P=QP^3(1+Q)$, and on them $N_1$ has mean one and $N_2=1$. The same means follow from the densities of the splitting types modulo $p$ \cite[Lemma A.1]{ST}. We use the twist argument because it explains why the averages of $N_1$, $N_1+N_2$ and $N_1$ are the small integers $1$, $2$ and $1$: they count Frobenius-stable orbits.

Adding the two contributions and using $Qg=Pt/(1-t)$, we obtain
\[
 P\sum_{n\ge0}\nu_nt^n=P^2(1+Qg)+QP^3(P+t+Qg),
\]
and multiplication by $(1-t)/P$ gives
\[
 (1-t)\sum_{n\ge0}\nu_nt^n=P(1-Qt)+QP^2(P+t-t^2)=P+QP^3-Q^2Pt-QP^2t^2.
\]
Comparison of coefficients gives the asserted measures.

We now impose the scaled pair condition. Substitution gives $\Delta(f)=2^{12}(-4A^3-27B^2)$, and away from $6$ the scaled pair is automatically integral. At three an integral pair has $v_3(\Delta(E_{A,B}))\le1$ precisely when $A$ is a unit, since otherwise both terms of $\Delta(E_{A,B})$ are divisible by $27$. Put $c'\coloneqq c/3$. The identity
\[
 J/27=(8ae+bd)c'-2c'^3-ad^2-eb^2
\]
shows that $J\in27R$ if and only if $c'\in R$, since for $v_3(c')<0$ the cubic term has strictly smallest valuation. We then have $I/3=4ae-bd+3c'^2$, so the remaining condition is that $4ae-bd$ be a unit. On this set $v_3(\Delta)=0$ and the raw calculation gives $\ell=m=1$. The condition on $c$ has measure $1/3$. For a unit $a$ exactly one residue of $e$ is excluded for each $b,d$, whereas for a nonunit $a$ both $b$ and $d$ must be units. This proves the claimed slices at three.

At two, $\Delta(E_{A,B})$ is odd when $B$ is odd and is divisible by four otherwise. Integrality of $A$ and oddness of $B$ give exactly $16\mid I$ and $v_2(J)=6$. In particular $v_2(\Delta)=12$ on this set.
\end{proof}

\subsection{The squarefree slice at two}
We compute the dyadic slice by separating the valuation of the leading coefficient from its unit square class. Multiplication by a unit square preserves both the weight and the measure in $(b,c,d,e)$. The four characters of the unit square classes, in the order $\chi_0,\chi_{-4},\chi_8,\chi_{-8}$, have values
\[
 (++++),\qquad (+-+-),\qquad (+--+),\qquad (++--)
\]
on $1,3,5,7$, respectively. Put
\[
 \hat c_2^{\mathrm{sf}}(\chi,n)\coloneqq\tfrac14\sum_{u=1,3,5,7}\chi(u)\nu_{2^nu}(\psi_{\Esf,2}),\qquad
 D_2^{\mathrm{sf}}(\chi,t)\coloneqq\sum_{n\ge0}\hat c_2^{\mathrm{sf}}(\chi,n)t^n\quad (|t|<1).
\]

\begin{lemma}\label{lem:seven}
The weight $\psi_{\Esf,2}$ is periodic modulo $128$, and
\begin{equation}\label{eq:seven}
\begin{aligned}
245760D_2^{\mathrm{sf}}(\chi_0,t)&=160+78t+331t^2+211t^3+489t^4+253t^5+525t^6+\frac{333t^7}{1-t},\\
D_2^{\mathrm{sf}}(\chi_{-4},t)&=\frac{7(1+2t^2)}{32768},\qquad D_2^{\mathrm{sf}}(\chi_8,t)=D_2^{\mathrm{sf}}(\chi_{-8},t)=\frac{1+2t^2}{16384}.
\end{aligned}
\end{equation}
In particular $D_2^{\mathrm{sf}}(\chi_0,1/\sqrt2)=(37+11\sqrt2)/16384$, and the mass in all five coordinates is $D_2^{\mathrm{sf}}(\chi_0,1/2)/2=3/4096$.
\end{lemma}

\begin{proof}
Call a form eligible if $16\mid I$ and $v_2(J)=6$. On this set \eqref{eq:transport} and $v_2(\Delta)=12$ bound the depth by six. We prove a sharper bound of four. At that depth we must count directions using only the coefficients modulo $128$, although the value congruence is modulo $256$.

We use two elementary lifting facts. At a simple residue root the linear term determines each successive digit of a lift. More generally, Newton lifting applies when the valuation of the value exceeds twice that of the derivative, by the Taylor remainder after the Newton correction. In particular a unit $u\equiv1\pmod8$ is a square, since at $x=1$ the polynomial $x^2-u$ satisfies $v_2(1-u)>2v_2(2)$.

First suppose that an eligible form has $v_2(a)\ge6$. We show that it is soluble. Write $k\coloneqq v_2(b)$. From $16\mid I$ we obtain $2v_2(c)\ge\min(k,4)$. If $k<4$, substitute $t=2^{6-k}w$ in $f(1,t)$ and divide by $2^6$. Before division the quadratic, cubic and quartic coefficients have valuations at least
\[
 12-3k/2,\qquad 18-3k,\qquad 24-4k,
\]
respectively, all greater than six. The reduction after division is linear with nonzero slope, so its root lifts.

If $k\ge4$, then $v_2(c)\ge2$. Only $9bcd$ and $-27ad^2$ can contribute to $J$ at valuation six. Hence $d$ is odd, and we have the further implication
\[
 v_2(a)>6,\quad v_2(b)\ge4
 \quad\Longrightarrow\quad v_2(b)=4,\quad v_2(c)=2.
\]
The polynomial $2^{-6}f(1,4w)$ is integral and reduces to a cubic with nonzero cubic coefficient. Its derivative modulo two has the form of a constant plus $w^2$, so at one of the two residue classes it is a unit. The value there is a residue square. Lift its square root arbitrarily and solve for $w$ with the lifted square fixed. Since $2^6$ is a square, this proves solubility.

Now suppose that $f$ takes a square value modulo $128$ at a primitive vector. Move that vector to the leading direction by a determinant-one integral substitution. If the new leading coefficient has valuation at least six, the preceding argument applies. Otherwise its valuation is even and at most four, so the congruence determines its unit part modulo eight as a square. The leading coefficient is then a square in $\Z_2$. Conversely, homogeneous rescaling of a genuine point gives a primitive congruence witness. Thus solubility on the eligible set is determined modulo $128$.

To bound the depth, move a direction counted at $j>4$ to $(1,0)$. The transformed coefficients would satisfy $v_2(a)\ge2j>6$ and $v_2(b)\ge j>4$, contrary to the implication above. Depths below four require at most six coefficient bits. At depth four the value congruence is modulo $256$, so we group the directions in each chart by their reduction modulo eight. At a counted lift $t$ we have $2^8\mid g(t)$ and $2^4\mid g'(t)$. In coordinates centered at $t$ the quadratic coefficient has valuation two by the same implication. Taylor expansion at $t$ therefore gives
\[
 2^7\mid g(t+8s),\qquad 2^4\mid g'(t+8s)\qquad(s\in\Z_2).
\]
Conversely, suppose a representative $t_0$ modulo eight satisfies $2^7\mid g(t_0)$ and $2^4\mid g'(t_0)$. In the centered coordinates the linear and quadratic coefficients have exact valuations four and two. The derivative stays divisible by $16$ at both lifts modulo $16$, while
\[
 g(t_0+8)-g(t_0)\equiv8g'(t_0)\equiv128\pmod{256}.
\]
Exactly one lift is counted. Thus at depth four the count, though not necessarily the individual lift, is determined modulo $128$. Together with the invariant and solubility tests this proves the asserted period.

For each fixed $a=2^nu\bmod128$ we now partition the $128^4$ residue classes of $(b,c,d,e)$ by eligibility, solubility and multiplicity. The entries in the table are the numbers of eligible soluble classes divided by $2^{15}$. All multiplicities not shown have count zero, and a star denotes all odd units. Since $128^4=2^{28}$, the slice is $2^{-13}$ times the scalar product of the row with $(1/2,1/4,1/5,1/6)$.
\begin{center}\small
\begin{tabular}{cc|rrrr}
$n$ & $u\bmod8$ & $m=2$ & $m=4$ & $m=5$ & $m=6$\\\hline
0 & 1 & 12 & 3 & 5 & 2\\
0 & 3,7 & 3 & 3 & 5 & 2\\
0 & 5 & 8 & 3 & 5 & 2\\
1 & $*$ & 3 & 0 & 3 & 3\\
2 & 1 & 24 & 6 & 11 & 5\\
2 & 3,7 & 6 & 6 & 11 & 5\\
2 & 5 & 16 & 6 & 11 & 5\\
3 & $*$ & 6 & 0 & 11 & 11\\
4 & $*$ & 0 & 24 & 39 & 15\\
5 & $*$ & 0 & 0 & 23 & 23\\
6 & $*$ & 0 & 0 & 55 & 39\\
$\ge7$ & $*$ & 0 & 0 & 23 & 39\\
\end{tabular}
\end{center}

The finite arithmetic is given in Appendix~\ref{app:seven}. The four nested coefficient ranges cover each residue class once, with a preliminary rejection when $4\nmid c^2-3bd$, since then $16\nmid I$. The other invariant tests are $I\equiv0\pmod{16}$ and $J\equiv64\pmod{128}$. The solubility test uses the two exhaustive charts, and the multiplicity count uses the same charts at depths one through four with the chosen integer lifts. Although the depth-four value is reduced modulo $256$, its total count is correct by the pairing of lifts just proved. There are at most $1+3+6+12+24=46$ cosets. At valuations five and six only two and one leading residues, respectively, remain distinct modulo $128$. Valuation seven represents the zero residue, so the last row applies at every larger valuation.

For example, the first row gives $2^{-13}(6+3/4+1+1/3)=97/98304$, whereas the second gives $43/98304$. Taking the four character averages yields
\[
 245760\bigl(\hat c_2^{\mathrm{sf}}(\chi,0),\ldots,\hat c_2^{\mathrm{sf}}(\chi,7)\bigr)=
 \begin{cases}
 (160,78,331,211,489,253,525,333)&\chi=\chi_0,\\
 (105/2,0,105,0,0,0,0,0)&\chi=\chi_{-4},\\
 (15,0,30,0,0,0,0,0)&\chi=\chi_8,\chi_{-8}.
 \end{cases}
\]
Summing the constant tail from $n=7$ gives \eqref{eq:seven}. Substitution of $t=1/\sqrt2$ gives the first evaluation. For the five-coordinate mass the leading coefficient has valuation $n$ with probability $2^{-n-1}$, so averaging the trivial row gives $D_2^{\mathrm{sf}}(\chi_0,1/2)/2$ as asserted.
\end{proof}

\subsection{Four central values}
The odd-prime slices depend only on the valuation of the leading coefficient. Consequently each of the four dyadic characters contributes a single Dirichlet $L$-function times a convergent product. For odd $p$ and $z\in\{1,-1\}$ define the correction factor $R_p(s,z)\coloneqq(1-zp^{-s})\sum_{j\ge0}\nu_{p^j}(\psi_{\Esf,p})(zp^{-s})^j$, its central value $\mathcal R_p(z)\coloneqq R_p(1/2,z)$, and
\begin{equation}\label{eq:polynomial}
 r_p(t)\coloneqq
 \begin{cases}P+QP^3-Q^2Pt-QP^2t^2&p>3,\\ QP(1-Qt)&p=3.\end{cases}
\end{equation}
Write $L^{(2)}$ for the Dirichlet $L$-function with the Euler factor at two omitted, and put $d_\chi\coloneqq D_2^{\mathrm{sf}}(\chi,1/\sqrt2)$.

\begin{lemma}\label{lem:square}
The signed series $D^{\sigma}(\psi_{\Esf},s)$ continue meromorphically to $\Re s>0$. Their central values satisfy
\begin{equation}\label{eq:square}
 \begin{aligned}
 D^{\sigma}(\psi_{\Esf})&=\sum_\chi \chi(\sigma)d_\chi L^{(2)}(1/2,\chi)
                 \prod_{p\ge3}\mathcal R_p(\chi(p)),\\
 (d_\chi)_\chi&=\frac{(37+11\sqrt2,7,2,2)}{16384}.
 \end{aligned}
\end{equation}
Moreover, $D^{+}(\psi_{\Esf})>D^{-}(\psi_{\Esf})$.
\end{lemma}

\begin{proof}
For odd $p$, multiplying the generating series of the slices in Lemma~\ref{lem:raw} by $1-t$ gives
\[
 (1-t)\sum_{j\ge0}\nu_{p^j}(\psi_{\Esf,p})t^j=r_p(t),\qquad\text{so}\qquad R_p(s,z)=r_p(zp^{-s}).
\]
Write the positive summation integer in \eqref{eq:slices} as $2^nm$ with $m$ odd. Fourier inversion at two gives
\[
 \nu_{\sigma 2^nm}(\psi_{\Esf,2})=\sum_\chi \hat c_2^{\mathrm{sf}}(\chi,n)\chi(\sigma)\chi(m).
\]
Summing first in $n$ and factoring the odd sum gives
\[
 D^{\sigma}(\psi_{\Esf},s)=\sum_\chi\chi(\sigma)D_2^{\mathrm{sf}}(\chi,2^{-s})L^{(2)}(s,\chi)
 \prod_{p\ge3}R_p(s,\chi(p)).
\]
These operations are absolutely convergent for $\Re s>1$. For $\Re s\ge b>0$ the factors at $p>3$ are $1+O(p^{-2}+p^{-1-2b})$ by \eqref{eq:polynomial}, so the products converge normally on compact subsets of $\Re s>0$. We give the continuation of the progression sums defining $L^{(2)}$ in the proof of Lemma~\ref{lem:sep}. Evaluating the dyadic factors by Lemma~\ref{lem:seven} proves \eqref{eq:square}.

For $p>3$ and real $|t|\le\sqrt Q$ we have
\[
 1-r_p(t)=Q^2(3-3Q+Q^2+Pt)+QP^2t^2\in[0,5Q^2].
\]
Indeed, $3-3Q-\sqrt Q>0$ and $3-3Q+Q^2\le3$. Thus $0<r_p(t)\le1$, and the same bounds hold for $r_3(t)$ by its formula.

Only the two odd characters contribute to $D^{+}(\psi_{\Esf})-D^{-}(\psi_{\Esf})$. Their $L$-series at $1/2$ converge by bounded partial sums and are strictly positive. In each block of eight, pair the positive entries with later negative entries, using the pairs $(1,3),(5,7)$ for $\chi_{-4}$ and $(1,5),(3,7)$ for $\chi_{-8}$. Each pair contributes positively. The correction factors just estimated and the two dyadic coefficients are positive. This proves the strict inequality.

At the mass point $s=1$, substitution gives
\[
 r_p(1/p)=\begin{cases}
 (1-p^{-2})\eta_{\Esf,p}&p>3,\\
 (1-3^{-2})\eta_{\Esf,3}/3&p=3,
 \end{cases}
 \qquad
 D_2^{\mathrm{sf}}(\chi_0,1/2)/2=3/4096=(1-2^{-2})\eta_{\Esf,2}/512.
\]
\end{proof}

\subsection{Numerical evaluation}
The squarefree enclosures in Theorem~\ref{thm:compare} follow from \eqref{eq:square} by interval arithmetic on the Euler products and on the progression sums defining the $L$-values.

\begin{lemma}\label{lem:sep}
The two enclosures for $D^{\sigma}(\psi_{\Esf})$ in Theorem~\ref{thm:compare} hold. Moreover,
\[
 0.28030876729<\eta_{\Esf}<0.28030876739.
\]
\end{lemma}

\begin{proof}
By \eqref{eq:square}, the term of character $\chi$ in the two squarefree quantities of Theorem~\ref{thm:compare} carries the multiplier $512(2+\chi(-1))$ and $1024(1+\chi(-1))$, respectively, in addition to the factors in \eqref{eq:square}. We enclose the products and the progression sums separately by rational intervals, so no numerical values of the real periods or special functions are required.

By the bounds for $r_p$ proved in Lemma~\ref{lem:square},
 omitting primes greater than $P_0\coloneqq10^{10}$ changes each product by at most $5\sum_{n>P_0}n^{-2}\le5/P_0$.

In Appendix~\ref{app:sqbound} we approximate square roots from below within $1/N_0$ for $N_0=10^{20}$ and replace each successive product by the greatest multiple of $1/N_0$ not exceeding it. Each derivative in $t$ has magnitude at most $Q^2+2Q\le1$, with bound $Q^2P$ for the scaled factor at three. Hence each prime adds at most $2/N_0$ to the error. The factors have magnitude at most one, so earlier errors do not increase. Including the omitted primes, the total error in each product is less than $6\cdot10^{-10}$. The separate coefficients involving radicals have errors less than $1/N_0$. The same procedure applied to the factors $1-2p^{-2}+p^{-3}\in(0,1)$ of $\eta_{\Esf}$ in \eqref{eq:density} gives the product over $3<p\le P_0$ within $P_0/N_0$, and the omitted factors lie in $[1-2/P_0,1]$.

We use the four progressions with $h_0=8$ and $r=1,3,5,7$ for $L^{(2)}(s,\chi)$. Put $N_1\coloneqq10^7$ and $n\coloneqq h_0N_1+r$. At $s=1/2$ the continued sum $\sum_{k\ge0}(h_0k+r)^{-s}$ differs from
\[
 \sum_{k=0}^{N_1-1}\frac{\sqrt{h_0k+r}}{h_0k+r}-\frac{2\sqrt n}{h_0}+\frac{\sqrt n}{2n}
\]
by at most $h_0/(16n^{3/2})$. To see this, set $g(x)\coloneqq(h_0x+r)^{-s}$. For $\Re s>1$ the sum over $k\ge N_1$ equals the integral of $g$ from $N_1$ to infinity plus $g(N_1)/2$ and the sum of the trapezoidal errors. Two integrations by parts give the error on $[k,k+1]$ as
\[
 \frac{g(k)+g(k+1)}2-\int_k^{k+1}g(x)\dd x
 =\frac12\int_k^{k+1}(x-k)(k+1-x)g''(x)\dd x.
\]
The errors are normally summable for $\Re s>0$, and the integral over the whole tail continues as $n^{1-s}/(h_0(s-1))$. At $s=1/2$ we have $g''\ge0$. Since $(x-k)(k+1-x)\le1/4$ on $[k,k+1]$, the sum of the errors is at most $-g'(N_1)/8=h_0/(16n^{3/2})$. The additional error from approximating the square roots and the reciprocals is at most $(N_1+3)/N_0$ for each progression. For the four-term signed sum the total error is less than $10^{-11}$.

Combining these bounds by rational interval arithmetic gives the endpoints in Theorem~\ref{thm:compare}, which are rounded outward. All comparisons use the rational endpoints before decimal conversion.

\end{proof}

\section{The sharp count and the two leading signs}\label{sec:count}
We now pass from the quartic count to the Selmer sum. The main term depends on the total measure of each real type. For the secondary term we integrate separately over the two signs of the leading coefficient, with density $|a|^{-1/2}$.

\subsection{Periodic approximations}
We apply the quartic counting theorem of Shankar and Taniguchi to the weights $\psi_{\cE}$ and $\psi_{\Esf}$. We use the definition of a large and locally well approximated weight in \cite[\S2]{ST}, stated before Theorem 5 there. In the present setting we need an expansion on nonsingular integral inputs of the form
\[
 \psi_{F,p}=1+\sum_{k\ge1}\varphi_{p,k},\qquad |\varphi_{p,k}|\le1,\qquad
 \operatorname{supp}\varphi_{p,k}\subseteq\{f:p^{2k}\mid n_0\Delta(f)\},
\]
where $n_0$ is a fixed positive integer and $\varphi_{p,k}$ has period dividing $p^{2k}$. We call a function strongly invariant if it is invariant under integral projectivities and multiplication by unit squares.

\begin{lemma}\label{lem:approx}
Both $\psi_{\cE}$ and $\psi_{\Esf}$ are fixed large and locally well approximated weights with strongly invariant terms in these expansions.
\end{lemma}

\begin{proof}
For $\psi_{\cE}$ we approximate the three conditions of solubility, integral multiplicity and admissibility of the scaled pair separately. At level $k\ge0$ let $\Phi_{p,k}$ be the product of three functions. The first is the indicator that the residue class of $f$ modulo $p^{2k}$ contains a soluble integral $p$-adic form. The second is $\bigl(1+\sum_{j=1}^k C_j\bigr)^{-1}$, with $C_j$ as in \eqref{eq:transport}. The third is the indicator that the scaled pair is integral and short-primitive if $k\ge3$ for $p>3$ or $k\ge6$ for $p=2,3$, and the constant one at earlier levels. In particular $\Phi_{p,0}=1$. Each function takes values in $[0,1]$ and is periodic modulo $p^{2k}$, since the last test needs precisions $v_p(48)+4$ and $v_p(1728)+6$ in $I$ and $J$, respectively. Each is also strongly invariant. Integral projectivities and unit-square scalings give bijections of the sets of lifts preserving solubility. Right translation by $K_p$ preserves the elementary divisors of a transformation, hence its depth, and scaling by a unit square preserves integrality at every depth. The conditions on the scaled pair depend only on invariant valuations. These invariances hold on the residue rings as well, since an invertible matrix modulo $p^{2k}$ lifts to an invertible integral matrix.

At every nonsingular input $\Phi_{p,k}$ eventually equals $\psi_{\cE,p}$. For the second factor this follows from the depth bound in Lemma~\ref{lem:local}. For the first, if an insoluble form is congruent to a soluble lift modulo $p^{2j}$, then \cite[Proposition 5.4]{ST} gives $v_p(\Delta)\ge2j+2$ at odd primes and $v_2(\Delta)\ge2j$ at two for $j\ge1$. Thus an insoluble nonsingular form eventually has no soluble lift in its residue class.

Set $\varphi_{p,k}\coloneqq \Phi_{p,k}-\Phi_{p,k-1}$ for $k\ge1$. If the first factor changes, the form is insoluble but has a soluble lift at level $k-1$. The same proposition at odd primes, including $j=k-1=0$, gives $v_p(\Delta)\ge2k$. At two we have $v_2(\Delta)\ge2k-2$, trivially for $k=1$. A new direction in the second factor requires $v_p(\Delta)\ge2k$ by Lemma~\ref{lem:local}. For $p>3$ failure of the pair condition when it is first imposed implies $p^4\mid I$ and $p^6\mid J$, hence $p^{12}\mid\Delta$. At $2$ and $3$ it suffices to take $v_p(n_0)\ge12$. The differences therefore have the required support, are bounded by one and are strongly invariant. For a nonsingular integral form only finitely many local factors can differ from one.

For $\psi_{\Esf}$ we use the local descriptions in Lemmas~\ref{lem:raw} and \ref{lem:seven}. The only nonzero difference needed is $\psi_{\Esf,p}-1$, at $k=1$ for odd primes and $k=4$ at two. The dyadic period $2^7$ divides $2^8$. For $p>3$ the difference vanishes unless $p^2\mid\Delta$, and at $2,3$ it suffices to take $v_p(n_0)\ge8$. Strong invariance follows from the intrinsic conditions on solubility, multiplicity and the scaled pair.
\end{proof}

\subsection{The count at quartic height}
We specify the real measures in the counting theorem. Fix a nonempty relatively compact open semialgebraic set $G_0$ in the positive component of $G(\R)$, invariant under left projective rotations. As in \cite[\S4.1, (12)]{ST}, let $S^{(i)}$ be the multiset of $G_0$-translates of a section of type $i$ over $\Ht(I,J)<1$, with each preimage counted. For Lebesgue measure on the coefficients put
\[
 V^\sigma(S^{(i)})\coloneqq\int_{S^{(i)},\ \sigma a>0}|a|^{-1/2}\dd f,\qquad
 \nu(\psi_F)\coloneqq\prod_p\int_{W(\Z_p)}\psi_{F,p}(f)\dd f.
\]
In lower unipotent, diagonal $\operatorname{diag}(t^{-1},t)$ and rotation coordinates we use $\dif\gamma=t^{-2}\dd u\,\dif t/t\dd k$, with the rotations of mass one, and $\Vol$ on $G(\R)$ denotes volume for $\dif\gamma$. Write $\mathcal F$ for a modular fundamental domain. The real stabilizer orders are $\varsigma_0=\varsigma_{2^\pm}=4$ and $\varsigma_1=2$.

\begin{proposition}\label{prop:sharp}
For either weight $\psi_F$, as $Z\to\infty$ and for every $\eps>0$,
\begin{equation}\label{eq:sharp}
\begin{aligned}
 N^{(i)}(\psi_F,Z)={}&\frac{\nu(\psi_F)\Vol(\mathcal F)\Vol(S^{(i)})}{\varsigma_i\Vol(G_0)}Z^{5/6}\\
 &+\frac{\sum_{\sigma=\pm}D^{\sigma}(\psi_{F}) V^\sigma(S^{(i)})}{4\varsigma_i\Vol(G_0)}Z^{3/4}
 +O_\eps(Z^{3/4-1/3804+\eps}).
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
We use \cite[Theorem 8.1]{ST} at quartic height, before the conversions in its \S8.2. The relevant counting functions there are $N$ at the start of \S4.1 and $M$ immediately before (23). Lemma~\ref{lem:approx} verifies the weight hypotheses. In \cite[\S8.1, Step 7]{ST} the factor $1/4$ in the secondary term comes from the slicing formula (22), independently of the stabilizer order.

The saving in the error term depends on summing the periodic differences before estimating the error. The term of modulus $n^2$ is supported on $n^2\mid n_0\Delta$. By \cite[(56)--(57) and Theorem 3]{ST} the terms with $n\ge Z^{1/12+\lambda}$ contribute
\[
 O_\eps\bigl(Z^{3/4-\lambda+\eps}+Z^{11/15+\eps}\bigr).
\]
Indeed, $n/\gcd(n,n_0)$ has square dividing $\Delta$, differs from $n$ by a bounded factor and has boundedly many preimages. For the retained levels the combined bulk and cusp estimates (62), (65), (68)--(70) and Step~7 of the same proof give the two coefficients for the full weight in \eqref{eq:sharp}. The remaining errors are bounded by a constant times $Z^{3/4+\eps}$ times
\[
 Z^{-\lambda}+Z^{-1/576+83\lambda/16+5\kappa/72}
 +Z^{-\kappa/6}+Z^{\lambda-\kappa/3}.
\]
Taking $\kappa=6\lambda$ and $\lambda=1/3804$ makes each exponent $-\lambda$. This uses the estimates after summation over levels rather than a sum of separate fixed-level error bounds.

The slice measure in the counting theorem is profinite probability on $(b,c,d,e)$ at a fixed nonzero leading integer $a$. At each prime the discriminant is a nonzero polynomial in these four variables, so its zero set has measure zero. The partial products of local weights lie in $[0,1]$ and decrease to the full product. Independence at finitely many primes and bounded convergence therefore identify the slice mass with $\prod_p\nu_{a}(\psi_{F,p})$, as in \eqref{eq:slices}. We also obtain the continuation of the series directly in Lemmas~\ref{lem:expansion} and \ref{lem:square}.
\end{proof}

\subsection{The invariant measure and signed moments}
We compute the real and finite factors in the orbit count using the same algebraic Jacobian. At the real place the distinction between the two signs of the leading coefficient occurs in the angular integral. A form with real roots contributes a period for each sign, whereas a positive definite form contributes just one period.

\begin{lemma}\label{lem:vol}
For either family we have $\nu(\psi_F)=\eta_{F}/(1536\zeta(2))$ and $\Vol(\mathcal F)=\pi/6$. For $i\in\mathcal I_\delta$,
\begin{equation}\label{eq:real}
 \frac{\Vol(S^{(i)})}{\Vol(G_0)}=\frac{2\pi}{27}\,8 f_\delta,
 \qquad \frac{(V^+,V^-)(S^{(i)})}{\Vol(G_0)}=
 \frac{C^{\delta}_{3/4}}{27}\begin{cases}(1,1)& i=0,1,\\(1,0)&i=2^+.\end{cases}
\end{equation}
\end{lemma}

\begin{proof}
We begin with sections of the invariant map. The invariance of $I,J$ under diagonals and interchange follows by substitution. For the shear $x\mapsto x+uy$ the infinitesimal operator
\[
 4a\partial_b+3b\partial_c+2c\partial_d+d\partial_e
\]
annihilates both invariants. These transformations generate the group.

Over $\mathbb C$, or over $\R$ given a real root, move a chosen root to infinity. A multiple root would give $a=b=0$, hence $4I^3=J^2$. For a simple root we have a cubic, on which the remaining affine transformations act by $p(x)\mapsto l^{-2}p(lx+m)$. There is a unique choice of $l$ making the cubic monic and then a unique $m$ making its quadratic coefficient zero. Substitution in the invariants gives exactly $P_{I,J}(x)$. Thus each choice of root determines one transformation to the section $y^4P_{I,J}(x/y)$. The discriminant of the cubic is $\Delta$. A conjugate nonreal pair makes the squared Vandermonde negative, so the number of real projectivities to this section is four for a form with a real root and $\Delta>0$, and two for $\Delta<0$.

For a real form without real roots, move its two upper-half-plane roots to the positive imaginary axis. If they lie on a common vertical line, a translation suffices. Otherwise use the circle through them with real center and send its two real endpoints to $0,\infty$ by a real fractional linear transformation preserving the upper half-plane. The image is the imaginary axis because the circle meets the real axis orthogonally. A dilation makes the two heights reciprocal. In the positive definite case the result is
\[
 f=q(x^4+y^4)+cx^2y^2,\qquad q>0,\quad c>2q.
\]
Here $I=c^2+12q^2$ and $J=72cq^2-2c^3$. The substitution $X=x-(c+6q)/3$ in $X(X+4q)(X+c+2q)$ gives $P_{I,J}(x)$. Conversely, for any $\Delta>0$ the distances from the largest cubic root to the other two recover $4q<c+2q$, and hence determine $q,c$ uniquely. The identity, interchange, a sign change of one variable and their product stabilize the representative. By the complex count the stabilizer has order at most four. Negation reverses $J$ and gives the negative definite orbit at the corresponding invariants. The forms with a real root and the positive definite forms are soluble over $\R$, whereas negative definite forms have neither a root nor a positive value.

We next compute the measure in section coordinates. At a place $v$, in the group chart
\[
 g=\begin{pmatrix}A'&B'\\C'&1\end{pmatrix},\qquad
 \dif\mu_G=\frac{\dif A'\dd B'\dd C'}{|A'-B'C'|_v^2},
\]
the pullback of coefficient measure under $(g,I,J)\mapsto gf_{I,J}$ for a local section $f_{I,J}$ is
\[
 |1/27|_v\dd\mu_G\dd I\dd J.
\]
Indeed, write an invertible matrix as a scalar times the displayed matrix in the bi-invariant density $|\det|_v^{-2}$ times the four entry measures. Removing the multiplicative measure in the scalar gives $\dif\mu_G$. The action on the five coefficients has determinant one, as one checks on diagonals, shears and interchange.

At the identity and the cubic section the three group columns of the derivative are the coefficient vectors of
\[
 xf_x-2f,\qquad xf_y,\qquad yf_x.
\]
The other columns are those of $-xy^3/3$ and $-y^4/27$. In the rows $a,b,c$ the first three columns have determinant $-3$ and the last two vanish. The full determinant is therefore $-1/27$. Translation extends the formula throughout the group chart. Over $\mathbb C$ every section is locally obtained from the cubic section by a projectivity depending on $(I,J)$, by the root description and the nonzero determinant. Such right multiplication preserves the product top form, since the terms involving derivatives in $I,J$ vanish on wedging with $\dif I\wedge\dif J$. The real definite sections admit local complexifications by the formulas in the simple ordered cubic roots, so the same algebraic determinant applies there. Changing variables on injective neighborhoods counts every preimage, as required for $S^{(i)}$.

The algebraic determinant over $\Q_p$ is likewise $\pm1/27$. At the cubic section the derivative is the same, and over the algebraic closure we can pass to any other representative by a projectivity. Both the coefficient and adjoint actions have determinant one, and derivatives of a varying projectivity add only orbit tangent columns to the invariant columns. In particular the local absolute factor is $|1/27|_p$. By the inverse function theorem we may choose local sections and change variables in injective charts. When integrating over the group for a fixed field orbit we divide by the order of its finite stabilizer, the number of preimages of each point. More explicitly, cover the nonsingular space by countably many local sections and their translates. On the invariant domain of each successive section retain only those invariants for which its orbit has not yet occurred. Equivalence of two sections on their common domain is an open condition by the same local inverse function theorem, so these restrictions are measurable.

In the differential measure $\mu_G$, the volume of $K_p$ is $1-p^{-2}$, since its reduction has $p(p^2-1)$ classes of volume $p^{-3}$ each. In Haar measure giving $K_p$ mass one, every soluble orbit over an allowed pair has integral of $\psi_{F,p}$ equal to one by Lemma~\ref{lem:local}. By \cite[Theorem 3.1]{ST}, valid over fields of characteristic different from $2,3$, the soluble orbits at fixed nonsingular invariants correspond to $E(\Q_p)/2E(\Q_p)$ and their stabilizers to $E(\Q_p)[2]$. Here the field has characteristic zero and the invariant curve is the short curve scaled by $2$. The ratio of these cardinalities is
\[
 \frac{|E(\Q_p)/2E(\Q_p)|}{|E(\Q_p)[2]|}=|2|_p^{-1}.
\]
Indeed, doubling is injective on a sufficiently small open parameter subgroup and multiplies its volume by $|2|_p$ by the inverse function theorem. The images of its cosets in the full compact group cover $2E(\Q_p)$ with multiplicity $|E(\Q_p)[2]|$.

Passing from $(I,J)$ to $(A,B)$ now gives
\[
 \int_{W(\Z_p)}\psi_{F,p}(f)\dd f
 =|48\cdot1728/27|_p(1-p^{-2})|2|_p^{-1}\eta_{F,p}
 =|1536|_p(1-p^{-2})\eta_{F,p}.
\]
Here $\eta_{F,p}$ is the allowed pair density of Lemma~\ref{lem:den}, with density one for $M$. The singular locus has measure zero as the zero set of a nonzero polynomial. Multiplication over $p$ proves the formula for $\nu(\psi_F)$.

For the real moments we average over left rotations, which preserve $G_0$. A projective angle uniform modulo $\pi$ gives slope density $\dif x/(\pi(1+x^2))$. By homogeneity the factor $(1+x^2)^{-1}$ cancels in the integral of $|a|^{-1/2}$, leaving the signed averages
\[
 \frac1\pi\int_{\pm f(x,1)>0}\frac{\dif x}{\sqrt{|f(x,1)|}}.
\]
They are invariant under all of $G(\R)$. Indeed, if $(x,1)g=(L,M)$, the factor $|\det g|/|M|^2$ from the twisted action is the absolute Jacobian of $x\mapsto L/M$. We may therefore evaluate each average at the section. For the cubic section we obtain $\Omega(E^{I,J})/\pi$ and $\Omega(E^{I,-J})/\pi$, the second by reflection since $-P_{I,J}(-x)=P_{I,-J}(x)$.

For the positive definite section we use evenness and substitute $z=x-1/x$ on $x>0$, followed by $w=qz^2$. We obtain
\[
 \begin{aligned}
 \int_{\R}\frac{\dif x}{\sqrt{qx^4+cx^2+q}}
 &=2\int_{\R}\frac{\dif z}{\sqrt{(z^2+4)(qz^2+c+2q)}}\\
 &=2\int_0^\infty\frac{\dif w}{\sqrt{w(w+4q)(w+c+2q)}}.
 \end{aligned}
\]
Set $a_0\coloneqq4q$ and $b_0\coloneqq c+2q$, so $0<a_0<b_0$. The map
\[
 w\longmapsto -a_0\frac{w+b_0}{w+a_0}
\]
takes the positive ray onto $(-b_0,-a_0)$ and preserves $|\dif w|/\sqrt{|w(w+a_0)(w+b_0)|}$ by differentiation. The two positive intervals of the cubic therefore contribute equally. After the translation to $P_{I,J}$, the last displayed integral with its factor two is exactly $\Omega(E^{I,J})$. Thus the positive definite orbit contributes $\Omega(E^{I,J})/\pi$ to the positive average and zero to the negative one. Its negative is insoluble and supplies no additional period.

These moments are finite after integration over the invariant box. For bounded $x$ we first integrate $|P_{I,J}(x)|^{-1/2}$ in $J$, obtaining a uniform bound by translation. At infinity the integrand is uniformly $O(|x|^{-3/2})$. On the real group $\dif\mu_G=2\pi\dd\gamma$, since the derivative in $(\log t,u,\vartheta)$ at the identity has absolute determinant two and the rotation measure is $\dif\vartheta/\pi$. An integral reflection interchanges the two determinant components, so we need only one for the modular quotient. In the coordinates $u+it^2$ its volume is
\[
 \Vol(\mathcal F)=\frac12\int_{-1/2}^{1/2}\frac{\dif u}{\sqrt{1-u^2}}=\frac\pi6.
\]
The area of the invariant box of sign $\delta$ is $8f_\delta$, giving the first formula in \eqref{eq:real}. By symmetry under $J\mapsto-J$ each period integrates to $C^{\delta}_{3/4}/2$. Multiplying the angular averages by $2\pi/27$ proves the second formula. These are moments over the sublevel set, with no additional weight $\Ht(f)^{-3/4}$. For instance, for the constant weight one both signed series would be $\zeta(s)$, so the total slice contribution before division by the stabilizer order is twice as large for a form with real roots as for a definite form. The bulk coefficient per type at quartic height is then $2\zeta(2)\,8f_\delta/(27\varsigma_i)$.
\end{proof}

\subsection{The passage to elliptic curves}
We now identify the coefficient in the Selmer sum, keeping the two signed series separate.

\begin{proposition}\label{prop:conversion}
For $F\in\{\cE,\Esf\}$ and $\delta\in\{+,-,\pm\}$, the asymptotic formulas \eqref{eq:sum} and \eqref{eq:mean} hold with the constants in \eqref{eq:constants}.
\end{proposition}

\begin{proof}
For either sign the sum of $1/\varsigma_i$ over $i\in\mathcal I_\delta$ is $1/2$. By Proposition~\ref{prop:sharp} and Lemma~\ref{lem:vol}, the coefficient of $X^{5/6}$ in the nonidentity sum is therefore
\[
 \frac{\eta_{F}}{1536\zeta(2)}\frac\pi6\frac{2\pi}{27}\,8f_\delta\frac12\theta^{5/6}=2c_{\delta,F}.
\]
Subtracting $2\#F_X^{\delta}$ cancels this term by Lemma~\ref{lem:den}. Both the error in that lemma and the error in \eqref{eq:generic} are absorbed by the error in \eqref{eq:sum}.

All the secondary contributions have the common multiplier $\theta^{3/4}C^{\delta}_{3/4}$. For positive discriminant, type $0$ contributes both signed series with divisor $4\cdot4\cdot27$, while type $2^+$ contributes only the positive series with the same divisor. For negative discriminant, type $1$ contributes both signed series with divisor $4\cdot2\cdot27$. On restoring the identity contribution we obtain \eqref{eq:sum} with
\begin{equation}\label{eq:Cformula}
 C^{(2)}_{+,F}=\frac{\theta^{3/4} C^{+}_{3/4}}{432}\bigl(2D^{+}(\psi_{F})+D^{-}(\psi_{F})\bigr),\qquad
 C^{(2)}_{-,F}=\frac{\theta^{3/4} C^{-}_{3/4}}{216}\bigl(D^{+}(\psi_{F})+D^{-}(\psi_{F})\bigr).
\end{equation}
Since $\theta^{3/4}=2^{15/2}3^{9/4}$, division by $c_{\delta,F}$ from \eqref{eq:density} gives the formulas for $\kappa_{+,F}$ and $\kappa_{-,F}$ in \eqref{eq:constants}. Here we have used $\Ht(f)=\theta\Ht(E)$ and \eqref{eq:real} directly in place of the $2^6X$ conversion in the proof of \cite[Theorem 5]{ST} and the evaluated volumes of \cite[Corollary 8.6]{ST}.

For both families Lemma~\ref{lem:den} gives
\[
 \#F_X^{\delta}=c_{\delta,F}X^{5/6}\bigl(1+O_\eps(X^{-1/6+\eps})\bigr).
\]
Dividing \eqref{eq:sum} by this count proves \eqref{eq:mean}. For the union of the two signs we add the two sums and the two counts before dividing. Since $c_{+,F}:c_{-,F}=1:4$, the resulting coefficient is $\kappa_{\pm,F}=\frac15\kappa_{+,F}+\frac45\kappa_{-,F}$.
\end{proof}

\section{The full family}\label{sec:full}
We express the signed series for the full family as a sum of quadratic Dirichlet $L$-functions with explicit local factors. In contrast to the squarefree case, the local density can depend on the unit part of the leading coefficient at every odd prime. We separate this dependence by Fourier inversion on the unit square classes. At the central point we can then impose short primitivity by a single scalar factor at each prime.

\subsection{The character expansion}
We first describe the local coefficients and give a uniform error bound for computing them by residue classes. Multiplication of a form by a unit square preserves both its weight and Haar measure in the four remaining coefficients. Thus, for a weight $S_p\in\{\psi_{\cE,p},M_p\}$ and each $j\ge0$, the function $u\mapsto \nu_{p^ju}(S_p)$ on $\Z_p^\times$ factors through
\[
 U_p\coloneqq\Z_p^\times/(\Z_p^\times)^2.
\]
At $2$ we identify $U_2$ with the four odd residue classes modulo $8$. At an odd prime $U_p$ has order two, with nontrivial character $\Leg p$. For odd $p$ put
$\alpha_p(j)\coloneqq\frac12\sum_{u\in U_p}\nu_{p^ju}(S_p)$ and $\beta_p(j)\coloneqq\frac12\sum_{u\in U_p}\nu_{p^ju}(S_p)\bigl(\frac up\bigr)$, and at $2$ put $\hat c_2(\rho,j)\coloneqq\frac14\sum_{u\in U_2}\nu_{2^ju}(S_2)\rho(u)$ for $\rho\in\widehat U_2$. These are unit averages, without the additive measure of the valuation shell. For $z\in\{1,-1\}$ define
\begin{equation}\label{eq:shell}
\begin{gathered}
 A_p(s,z)\coloneqq\sum_{j\ge0}\alpha_p(j)(zp^{-s})^j,\qquad
 B_p(s,z)\coloneqq\sum_{j\ge0}\beta_p(j)(zp^{-s})^j,\\
 D_2(\rho,t)\coloneqq\sum_{j\ge0}\hat c_2(\rho,j)t^j\quad(|t|<1).
\end{gathered}
\end{equation}
We add the superscript $M$, as in $\alpha_p^M$, $A_p^M$ and $D_2^M$, when $S_p=M_p$, and omit it when $S_p=\psi_{\cE,p}$. We omit $s$ from the arguments when $s=1/2$.

On the nonsingular locus the weights are locally constant. Indeed, every soluble form there represents a nonzero square, as in the proof of Lemma~\ref{lem:local}, so solubility is open. Insolubility is also open, since the primitive directions form a compact set and the squares form a closed set. The transporter count is locally constant by Lemma~\ref{lem:local}, and the conditions on the short pair are congruences. The discriminant does not vanish identically on any slice with fixed $a\ne0$, so the singular forms on that slice have measure zero. We may therefore evaluate the slice integrals by successive subdivision into residue classes. For the central integral \eqref{eq:kernel} the same argument applies by domination by the integrable positive kernel.

There is an explicit stopping rule for this subdivision. At depth $r\ge1$ we compute $C_1,\ldots,C_r$ from \eqref{eq:transport} and assign weight zero to forms with $C_r>0$. Each such direction satisfies the congruences at every smaller depth, so $m_p\ge r+1$. The loss in the mean at fixed $a$ is at most $1/(r+1)$. If $C_r=0$, all subsequent counts vanish and $m_p$ is known exactly.

For these remaining forms we test $g(t)\equiv y^2\pmod{p^{2r+2v_p(2)}}$ in both charts, taking the direction $t$ to the same precision. If a solution has $v_p(y)<r$, the congruence gives $v_p(g(t)-y^2)>2v_p(2y)$, so Hensel's lemma applies in $y$. Otherwise $p^{2r}\mid g(t)$, whence $v_p(g'(t))<r$ because $C_r=0$. Hensel's lemma now gives a zero of $g$ in the same chart. Conversely, a genuine solution reduces to a solution of the congruence. We take the coefficient precision large enough also to decide the conditions on the short pair.

Summing the errors for $0\le j<N$ with weights $p^{-j/2}$ and bounding the remaining coefficients by one gives an absolute error in any central factor of at most
\[
 \frac{(r+1)^{-1}+p^{-N/2}}{1-p^{-1/2}}.
\]
This direct evaluation is slower than the one in Lemma~\ref{lem:small} but needs no information on the proportions of forms in the successive subdivisions. The precision needed for a unit character is additional to the valuation cutoff. For example, to evaluate all four dyadic characters at valuation $N-1$ one generally needs the argument modulo $2^{N+2}$.

\begin{lemma}\label{lem:expansion}
Let $S_p=\psi_{\cE,p}$ for every $p$. For a finite set $T$ of odd primes put
\[
 n_T\coloneqq\prod_{q\in T}q,\qquad
 \chi_T\coloneqq\prod_{q\in T}\Leg q.
\]
Take $\rho$ in the order $\chi_0,\chi_{-4},\chi_8,\chi_{-8}$, each viewed as a primitive Dirichlet character, with conductor one in the trivial case. Define
\[
 \chi\coloneqq\rho\chi_T,\qquad z_2\coloneqq\chi_T(2),\qquad
 z_p\coloneqq\rho(p)\chi_{T\setminus\{p\}}(p)\quad(p>2).
\]
Then $D^{\sigma}(\psi_{\cE},s)$ is the sum over $(T,\rho)$ of the terms
\begin{equation}\label{eq:expansion}
\begin{aligned}
 &\chi(\sigma)L(s,\chi)\,(1-\ind_{\rho=\chi_0}z_2\,2^{-s})D_2(\rho,z_22^{-s})\\
 &\qquad{}\times\prod_{p\in T} B_p(s,z_p)
 \prod_{\substack{p>2\\p\notin T}}(1-z_p p^{-s}) A_p(s,z_p).
\end{aligned}
\end{equation}
The sum gives a meromorphic continuation to $\Re s>0$ and converges normally on compact subsets away from the pole at $s=1$.
\end{lemma}

\begin{proof}
In the Fourier expansion at the integer $\sigma 2^k\prod_{p>2}p^{j_p}$, let $T$ consist of the odd primes at which we select the nontrivial character. At each prime we evaluate this character on the unit remaining after removal of the local prime power. The product of all character values, including the dyadic one, is therefore
\[
 \chi(\sigma)\chi_T(2)^k\prod_{p>2}z_p^{j_p}.
\]
Summing over the valuations gives the factors \eqref{eq:shell}. At each prime unramified in $\chi$ we have $z_p=\chi(p)$, so we can extract the Euler factor of $L(s,\chi)$ there. This accounts for both the product over $p\notin T$ in \eqref{eq:expansion} and the factor at $2$ when $\rho=\chi_0$.

We justify the expansion by estimating the two Fourier coefficients at $p>3$. Fix $a=p^ju$. Among the $p^4$ reductions of the other coefficients, exactly $p^2$ give the zero form or a scalar multiple of a square. If $j=0$, these are $\bar a$ times the squares of the $p^2$ monic quadratics in the chart $f(x,1)$. If $j>0$, a nonzero such form is a scalar multiple of $y^2$ times the square of a linear form. Counting the projective linear forms and including zero gives $1+(p+1)(p-1)=p^2$ possibilities.

Pair each form with its multiple by a fixed nonsquare unit. Outside the exceptional reductions just counted, both reductions have smooth points by \cite[Lemma 2.11(iii)]{FS}, applied over the finite residue field of odd characteristic. These points lift. The two forms have the same transporter count and satisfy the same conditions on the short pair. Thus only the exceptional reductions contribute to the half-difference of the two slice means, and
\[
 |\beta_p(j)|\le \frac{1}{2p^2}.
\]

For the trivial character we must also account for extra transporters. Their probability is at most
\[
 \mathbb E(C_1\mid a)=p^{-2}+p^{-1}\ind_{j\ge2}.
\]
Indeed, at each of the $p$ finite directions in the chart $f(t,1)$ we may vary $d$ to determine the derivative modulo $p$ and $e$ to determine the value modulo $p^2$. The joint probability is $p^{-3}$. At the remaining direction the conditions are exactly $j\ge2$ and $p\mid b$.

Failure of the short-pair condition at $p>3$ requires $p^4\mid I$. When $a$ is a unit we may vary $e$, and when $b$ is a unit we may vary $d$; in either case the probability is $p^{-4}$. If $j=1$ and $p\mid b$, the coefficient of $e$ in $I$ has valuation one, so the conditional probability is at most $p^{-3}$. If $j\ge2$ and $p\mid b$, we have already counted an extra transporter. Combining these bounds gives
\[
 0\le1-\alpha_p(j)\ll p^{-2}+p^{-1}\ind_{j\ge2}.
\]

At each fixed integer the absolute sum over the Fourier choices is bounded uniformly by a constant times $\prod_{p>3}(1+1/(2p^2))$. This proves absolute convergence of the expansion for $\Re s>1$ and justifies the rearrangements above. Now fix a compact set $\mathcal K$ in $\Re s\ge b>0$ avoiding $1$. For $p>3$ the factors at primes in $T$ are $O_b(p^{-2})$. At the remaining odd primes $p>3$, after extraction of the Euler factor, they are $1+O_b(p^{-2}+p^{-1-2b})$, since the term $p^{-1}\ind_{j\ge2}$ first occurs at $j=2$. The finitely many factors at $2$ and $3$ are uniformly bounded on $\mathcal K$.

For a nonprincipal $\chi$ of modulus $q=\cond(\rho)n_T$, periodic cancellation bounds its partial sums by $q$. Cutting the Dirichlet series at $q$ and applying partial summation to the tail gives
\[
 |L(s,\chi)|\ll_{\mathcal K} q^{1-b'},\qquad b'\coloneqq\min(b,1/2).
\]
Consequently the sum of the uniform majorants for the nonprincipal terms is bounded by a constant times $\prod_{p>2}(1+C_{\mathcal K}p^{-1-b'})$. For the single principal term we use the continuation of $\zeta(s)$. This proves the asserted normal convergence of \eqref{eq:expansion}.
\end{proof}

\subsection{Short primitivity at the center}
The central kernel becomes invariant under $G(\Q_p)$ after averaging over $K_p$. This invariance lets us remove the nonprimitive pairs by scaling the invariants, even though scaling a form need not preserve the coefficient lattice.

\begin{lemma}\label{lem:subtract}
For $M_p=(\ell_p/m_p)\ind_{(-I/48,-J/1728)\in\Z_p^2}$, every $\rho\in\widehat U_2$ and either valuation twist $z$, the central factors satisfy
\begin{equation}\label{eq:subtract}
\begin{gathered}
 A_p(z)=(1-p^{-9})A_p^M(z),\qquad B_p(z)=(1-p^{-9})B_p^M(z)\quad(p>2),\\
 D_2(\rho,z/\sqrt2)=(1-2^{-9})D_2^M(\rho,z/\sqrt2).
\end{gathered}
\end{equation}
More explicitly,
\[
 M_p=\ell_p/m_p\quad(p>3),\qquad M_3=(\ell_3/m_3)\ind_{3\mid c},\qquad
 M_2=(\ell_2/m_2)\ind_{16\mid I,\ 64\mid J}.
\]
When we compute $M_3$ by taking $c=3c'$ with $c'$ Haar uniform on $\Z_3$, the normalized integral must be multiplied by $1/3$.
\end{lemma}

\begin{proof}
At $3$ we have $I\equiv c^2\pmod3$, and for $3\mid c$ the expression for $J/27$ in Lemma~\ref{lem:raw} is integral. This proves the description of $M_3$, including the factor $1/3$ for the measure of $3\Z_3$. At all other primes the descriptions of $M_p$ follow directly from the denominators.

For \eqref{eq:subtract}, let $\xi$ be the unit character of the factor, namely $1$ for $A_p$, $\Leg p$ for $B_p$ and $\rho$ for $D_2$, and define the quadratic or trivial character
\[
 \xi_z(y)\coloneqq z^{v_p(y)}\xi(yp^{-v_p(y)})\qquad(y\in\Q_p^\times).
\]
The shell $v_p(a)=j$ has additive mass $(1-p^{-1})p^{-j}$. Thus each central factor in \eqref{eq:shell} for the weight $S_p$ takes the form
\begin{equation}\label{eq:kernel}
 \frac{1}{1-p^{-1}}\int_{W(\Z_p)}S_p(f)\xi_z(a)|a|_p^{-1/2}\dd f,
\end{equation}
where we set the kernel equal to zero at zero. The integral converges absolutely, since $0\le S_p\le1$ and $|a|_p^{-1/2}$ is integrable on $\Z_p$.

We average $\xi_z(a)|a|_p^{-1/2}$ over $K_p$ with Haar probability. The first row of a representative matrix gives a uniform projective direction by transitivity, and neither the determinant square nor a fourth power from a change of representative affects the kernel. Each ball of depth $j\ge1$ has probability $1/((p+1)p^{j-1})$. Thus the density relative to additive measure is $1/(1+p^{-1})$ on both $\Z_p$ in the chart $f(x,1)$ and $p\Z_p$ in the reciprocal chart. Substituting $x\mapsto1/x$ in the latter, we obtain the average
\[
 \mathcal V(f)\coloneqq\frac{1}{1+p^{-1}}\int_{\Q_p}
      \xi_z(f(x,1))|f(x,1)|_p^{-1/2}\dd x.
\]
Indeed the fourth power from homogeneity cancels the Jacobian after taking the inverse square root of its absolute value. The integral is absolutely convergent for nonsingular $f$, since every root in either compact chart is simple.

For $g\in G(\Q_p)$ write $(x,1)g=(g_1(x),g_2(x))$ using a matrix representative. In $(gf)(x,1)$ the multiplier of $f(g_1(x)/g_2(x),1)$ is $g_2(x)^4/\det(g)^2$. Its character is one, and its inverse square root in absolute value is $|\det g|_p/|g_2(x)|_p^2$, precisely the Jacobian of the projective substitution. Hence
\[
 \mathcal V(gf)=\mathcal V(f),\qquad \mathcal V(p^2f)=p\mathcal V(f).
\]

Both the coefficient cube and $S_p$ are $K_p$-invariant, so we may replace the kernel in \eqref{eq:kernel} by $\mathcal V(f)$. We now disintegrate \eqref{eq:kernel} over the invariant pairs as in Lemma~\ref{lem:vol}. In the nonprimitive part of $M_p$ the substitution $(A,B)\mapsto(p^4A,p^6B)$ has measure factor $p^{-10}$. On the corresponding fibers multiplication of forms by $p^2$ induces a bijection of field orbits preserving solubility and stabilizers. By Lemma~\ref{lem:local}, every soluble orbit on either fiber meets the cube and has orbital mass one with the weight $1/m_p$. The only further factor is therefore $p$ from $\mathcal V(p^2f)$. The omitted integral is $p^{-9}$ times the whole integral, as claimed. All changes of variables are justified by the absolute bound from \eqref{eq:kernel} with trivial character. The factor $1-p^{-9}$ is an identity at the center, not a coefficientwise subtraction in \eqref{eq:shell}.
\end{proof}

\subsection{Central factors at small primes}
We compute the central factors at $2$ and at the odd primes $p\le29$ by integrating \eqref{eq:kernel} on affine lattices. Since $M_p=\ell_p/m_p$ for $p>3$, the weight is $M_p$ at every one of these primes. For an odd prime, we distinguish the factor at $p\notin T$ from the one at $p\in T$ by writing
\[
 \mathcal A_p(z)\coloneqq(1-z/\sqrt p)A_p^M(z),\qquad
 \mathcal B_p(z)\coloneqq B_p^M(z).
\]

\begin{lemma}\label{lem:small}
The following table gives centers for $D_2^M(\rho,z/\sqrt2)$ in the character order of Lemma~\ref{lem:expansion}, in units of $10^{-12}$. The last column bounds the absolute error for every entry in its row.
\begin{center}\small\begin{tabular}{c|rrrr|r}
$z$ & $\chi_0$ & $\chi_{-4}$ & $\chi_8$ & $\chi_{-8}$ & error\\\hline
$+$ & 6828617742 & 892103282 & 298818788 & 298818788 & 2447\\
$-$ & 1910648195 & 892103282 & 298818788 & 298818788 & 2447\\
\end{tabular}\end{center}
At each odd $p\le29$ we use $\ell_p/m_p$ with Haar probability on the indicated lattice, with $c'$ uniform on $\Z_p$ in the middle coefficient. At $3$ the lattice with middle coefficient $3c'$ gives the normalized integral of $M_3$ described in Lemma~\ref{lem:subtract}. All centers and radii in the next table are in units of $10^{-9}$. For either twist $z$, the radius for $\mathcal A_p(z)$ is $(1-z/\sqrt p)\varpi_p+1$, where $\varpi_p$ is the tabulated radius for $\mathcal B_p(z)$.
\begin{center}\small\begin{tabular}{c|rrr|rr}
$p$, middle coefficient & $\mathcal A(+)$ & $\mathcal A(-)$ & $\mathcal B$ & $\varpi_p$ & subdivisions\\\hline
$3,3c'$ & 859564832 & 872315955 & 39939355 & 12339 & 23\\
$5,c'$ & 946445241 & 946723068 & 16831984 & 30058 & 15\\
$7,c'$ & 971852040 & 971911422 & 8985368 & 35226 & 13\\
$11,c'$ & 988257663 & 988272574 & 3799285 & 33029 & 11\\
$13,c'$ & 991489371 & 991495630 & 2753467 & 73586 & 10\\
$17,c'$ & 994645759 & 994652832 & 1631316 & 486275 & 8\\
$19,c'$ & 995724702 & 995729003 & 1314058 & 345861 & 8\\
$23,c'$ & 995358755 & 995359111 & 904939 & 2385656 & 7\\
$29,c'$ & 997069335 & 997069462 & 574371 & 1459148 & 7\\
\end{tabular}\end{center}
\end{lemma}

\begin{proof}
We describe the subdivision in Appendix~\ref{app:subdivision}. We keep separate the subdivision of coefficient space, which determines the measure, and the subdivision of projective directions, which determines solubility and the transporter count. A cell in coefficient space is an affine lattice
\[
 f_0+\Lambda,\qquad \Lambda=\sum_{i=1}^5\Z_p v_i,
\]
with its conditional Haar probability. Initially $f_0=0$ and the $v_i$ are the coordinate vectors, with the middle vector multiplied by $w=3$ at $p=3$ and $w=1$ otherwise. Each subdivision of a cell has $p$ equally likely children, so a cell reached after $b$ subdivisions has probability $p^{-b}$.

For the directions we begin with the $p$ disks modulo $p$ in the chart $f(1,t)$ and the disk at $0\bmod p$ in the chart $f(t,1)$. Consider a disk of depth $l$ with center $t$ in a chart $g$, reached because all its ancestors satisfy the transporter congruences. Put
\[
 g_{l,t}(X)\coloneqq p^{-2(l-1)}g(t+p^{l-1}X).
\]
The polynomial is integral. For $l>1$ this follows by Taylor expansion, since the parent conditions give $p^{2(l-1)}\mid g(t)$ and $p^{l-1}\mid g'(t)$. The disk corresponds to $X\in p\Z_p$, and its center contributes to $C_l$ precisely when
\[
 g_{l,t}'(0)\equiv0\pmod p,\qquad g_{l,t}(0)\equiv0\pmod{p^2}.
\]
In this case we increase the running count $m$, initially one, by one and replace the disk by its $p$ children. Otherwise no descendant contributes. We count every such center even after finding a soluble direction, since we need the full denominator in Lemma~\ref{lem:local}.

The factor removed from $g$ in defining $g_{l,t}$ is a square. At odd $p$, if $g_{l,t}(0)$ is a unit, its residue decides whether $g_{l,t}$ represents a square on the disk. If $g_{l,t}(0)\equiv0\pmod p$ and $g_{l,t}'(0)$ is a unit, we lift the zero. When the derivative is a nonunit, a value of valuation one retains that valuation throughout the disk, and a value divisible by $p^2$ satisfies the transporter test.

At $2$ an odd derivative $g_{l,t}'(0)$ suffices for solubility. Choose $y$ of the same parity as $g_{l,t}(0)$ and lift the zero of $g_{l,t}(X)-y^2$ at $X\equiv0\pmod2$. If the derivative is even, the values on even arguments are constant modulo $4$. A residue of $2$ or $3$ excludes a square, while a residue of $0$ calls for subdivision. In the remaining case, $g_{l,t}(0)\equiv1\pmod4$, a square occurs exactly when $g_{l,t}(0)$ or $g_{l,t}(2)$ is $1\bmod8$. Indeed, translating an even argument by $4$ preserves the value modulo $8$. An odd square root modulo $8$ lifts by changing the next bit of the root at each stage, just as a nonzero square root at an odd prime lifts by the simple-root criterion.

Each digit of a value or derivative queried in these tests is a digit of a linear functional on the affine lattice. If the required digits are not fixed, consider the first variable digit and choose a basis vector whose image is nonzero in that position. By adding suitable multiples of this vector to the others we cancel their digits in that position. Multiplying the chosen vector by $p$ then gives a basis for the kernel of the digit map on $\Lambda$, since the new lattice lies in the kernel and has index $p$. Translating $f_0$ by $0,\ldots,p-1$ times the original chosen vector gives the $p$ cosets, all of equal measure.

For $M_2$ we must also decide $16\mid I$ and $64\mid J$ on each candidate cell. It suffices to evaluate both polynomials at $f_0$ and at offsets obtained by adding at most three basis vectors, allowing repetitions. Indeed, a polynomial in the five lattice parameters of total degree at most three has an expansion in the products $\prod_i\binom{x_i}{k_i}$ with $\sum_i k_i\le3$. The coefficients are finite differences at zero, determined by these evaluations. If the values are constant modulo the specified power, all the nonconstant coefficients vanish modulo that power. The binomial polynomials are integral and continuous on $\Z_p$, so the same congruence holds everywhere on the cell. The converse follows by restriction.

We reject a cell if its fixed low bits violate either congruence and accept the invariant conditions when both are determined and satisfied. Otherwise we bisect along a basis vector involved in a varying value, up to a limit of $56$ subdivisions at $2$. The precision of the projection to the leading coefficient is at most the number $b$ of subdivisions, by the lattice index. Moreover, $\Lambda$ contains $p^{b+v_p(w)}\Z_p^5$, in particular $2^b\Z_2^5$ at $2$. Since a chart evaluation has a unit coefficient, repeated subdivision of a direction must eventually require a new coefficient digit. We bound the contribution of any cell still unresolved at the subdivision limit by absolute values.

To compute this bound and the contributions of the resolved cells, project $f_0+\Lambda$ onto the leading coefficient. The projection is Haar uniform on $a_0+p^{h_a}\Z_p$, where $a_0$ is the leading coefficient of $f_0$ and $h_a$ is the minimum valuation of the leading entries of the $v_i$. If $j=v_p(a_0)<h_a$, the conditional mean of the kernel, including the prefactor in \eqref{eq:kernel}, is
\[
 \frac{(z\sqrt p)^j}{1-p^{-1}}\,
 \Avg_{u\in p^{-j}a_0+p^{h_a-j}\Z_p}\xi(u).
\]
At $2$ we need at most three bits of the unit. If $a_0\equiv0\pmod{p^{h_a}}$, the mean is zero for nontrivial $\xi$ by unit averaging. For trivial $\xi$, summing the valuation shells gives $(z\sqrt p)^{h_a}/(1-z/\sqrt p)$.

On a soluble cell satisfying the invariant conditions we multiply this mean by the cell probability and divide by $m$. For an unresolved cell we use the positive kernel with $z=1$ and $\xi=1$, divided by the current lower bound for $m$, without imposing solubility or the invariant conditions. This bounds the absolute contribution because $|\xi|=1$ on units and the final denominator can only increase. For ordinary mass we use the same bound with kernel one.

Before rounding, the error bound for $M_2$ is less than $2.4463\cdot10^{-9}$, and at each odd prime it is less than $\varpi_p-1$ in the units of the table. As a check, the intervals obtained by adding the possible unresolved mass to the confirmed ordinary mass contain $3/2048$ for $M_2$, $8/9$ for the normalized $3c'$ lattice at $3$, and $1-p^{-2}$ at every $p\ge5$. These are the masses from Lemma~\ref{lem:vol} before imposing primitivity, with the normalization at $3$ as in Lemma~\ref{lem:subtract}.
\end{proof}

\subsection{Estimates at the remaining primes}
For $p\ge11$ we bound both central factors using the exceptional reductions in the proof of Lemma~\ref{lem:expansion}. For the nontrivial character we also need a lower bound, which comes from the shell of unit leading coefficients.

\begin{lemma}\label{lem:large}
For $M_p$ at $p\ge11$, put $t\coloneqq p^{-1/2}$. Then
\[
\begin{gathered}
 1-3p^{-2}\le \mathcal A_p(+)\le1,\qquad 1-\frac{3p^{-2}}{1-t}\le\mathcal A_p(-)\le1+\frac{3tp^{-2}}{1-t},\\
 \left|2p^2\mathcal B_p(z)-(1-p^{-1})\right|\le p^{-1}+\frac{t}{1-t},\qquad
 |\mathcal B_p(z)|\le\frac{1}{2p^2(1-t)}.
\end{gathered}
\]
\end{lemma}

\begin{proof}
Without conditions on the short pair, the only losses in the trivial coefficient come from exceptional reductions and extra transporters. By the counts in the proof of Lemma~\ref{lem:expansion},
\[
 0\le1-\alpha_p^M(j)\le2p^{-2}+p^{-1}\ind_{j\ge2}.
\]
Multiplying by $(1-t)t^j$ and summing gives $2p^{-2}+p^{-1}t^2=3p^{-2}$ as an upper bound for $1-\mathcal A_p(+)$. For the negative twist, $1-\mathcal A_p(-)=(1+t)\sum_j(1-\alpha_p^M(j))(-t)^j$. The terms with $j$ even are at most $(2p^{-2}+p^{-1}t^2)/(1-t^2)$ in total, and those with $j$ odd at least $-(2p^{-2}t+p^{-1}t^3)/(1-t^2)$. Since $p^{-1}t^2=p^{-2}$, multiplication by $1+t$ gives the two bounds for $\mathcal A_p(-)$.

For $j=0$, pair the slice with square leading coefficient with its multiple by a nonsquare unit. The first form is soluble at $(1,0)$, and both have the same denominator. Thus the difference of their weights is nonnegative. On the exceptional set, of probability $p^{-2}$, the reduction has at most two zero directions, both finite in the chart $f(x,1)$. Each is a multiple root. Conditional on the reduction, the probability that any one of these directions contributes to $C_1$ is $1/p$, by variation of the next digit of $e$.

If none contributes, then $m=1$. The nonsquare twist has no square value away from the zero directions, and on their disks every value has valuation one. The twist is therefore insoluble and the difference of the weights is one. The union bound over the two possible directions now gives
\[
 1-2/p\le 2p^2 \beta_p^M(0)\le1.
\]
For each $j\ge1$ we have $|\beta_p^M(j)|\le1/(2p^2)$ by the argument of Lemma~\ref{lem:expansion}.
 Summing the geometric tail proves both estimates for $\mathcal B_p(z)$.
\end{proof}

\subsection{Central values and the omitted conductors}
We use an elementary estimate with an explicit constant for the conductors omitted from the finite sum. For the conductors we retain, a midpoint approximation gives a uniform error bound in terms of the modulus.

\begin{lemma}\label{lem:theta}
Let $\chi$ be a primitive nontrivial real Dirichlet character of conductor $q$ occurring in \eqref{eq:expansion}. Then
\[
 |L(1/2,\chi)|\le4q^{1/4}.
\]
For every integer $m\ge1$ and $b=m-1/2$, the approximation

\begin{equation}\label{eq:midpoint}
 \sum_{a=1}^{q-1}\chi(a)\left(\sum_{j=0}^{m-1}(a+jq)^{-1/2}-\frac{2\sqrt{a+bq}}q\right)
\end{equation}
to $L(1/2,\chi)$ has absolute error at most $\sqrt q\,b^{-3/2}(1/b+2/3)/32$.
\end{lemma}

\begin{proof}
Each odd component of $\chi$ is a nontrivial Legendre character of prime conductor. The four dyadic characters have conductors $1,4,8,8$, respectively, as one sees from their values on the odd classes modulo $8$. The Chinese remainder theorem therefore gives primitivity of the product and $q=\cond(\rho)n_T$.

To keep track of the constant, let $r\in\{0,1\}$ be defined by $\chi(-1)=(-1)^r$ and put
\[
 \Theta(t)\coloneqq\sum_{n\ge1}n^r\chi(n)e^{-\pi n^2t/q}\qquad(t>0).
\]
The finite Fourier sums satisfy
\[
 \sum_{a\bmod q}\chi(a)e^{2\pi iak/q}=\chi(k)\mathfrak g,\qquad |\mathfrak g|=\sqrt q,
\]
where $\mathfrak g$ is the sum at $k=1$. For $k$ a unit this follows by a change of variables, since $\chi$ is real. Otherwise primitivity gives a unit $u\equiv1\pmod{q/\gcd(k,q)}$ with $\chi(u)\ne1$. Replacing $a$ by $ua$ fixes the additive character and multiplies the sum by $\chi(u)$, so the sum vanishes. Finite Parseval now gives the stated modulus of $\mathfrak g$.

The Fourier transform at $y$ of $x^re^{-\pi t x^2/q}$ is
\[
 (q/t)^{1/2}(-iqy/t)^r e^{-\pi qy^2/t},
\]
by Gaussian integration and differentiation. Applying Poisson summation in each residue class, or equivalently expanding the periodization of this function in its absolutely convergent Fourier series of period $q$, gives
\[
 \Theta(t)=w t^{-1/2-r}\Theta(1/t),\qquad
 w\coloneqq(-i)^r\mathfrak g/\sqrt q,\qquad |w|=1.
\]
Here the sum over all integers is twice the positive sum because the parity of $\chi$ agrees with that of $x^r$.

For $\Re s>1$ the Mellin integral of $\Theta$ is
\[
 \int_0^\infty\Theta(t)t^{(s+r)/2}\frac{\dif t}{t}
   =(q/\pi)^{(s+r)/2}\Gamma((s+r)/2)L(s,\chi).
\]
Splitting at one and applying the transformation on $(0,1)$ continues the integral to all $s$ by exponential decay. At $s=1/2$ the two integrals over $[1,\infty)$ agree up to the factor $w$. Writing $\iota\coloneqq(1/2+r)/2$ and taking absolute values gives
\[
\begin{aligned}
 |L(1/2,\chi)|
 &\le\frac{2}{\Gamma(\iota)}\sum_{n\ge1}n^{-1/2}
       \int_{\pi n^2/q}^\infty e^{-u}u^{\iota-1}\dd u\\
 &\le4(q/\pi)^{1/4}\frac{\Gamma(\iota+1/4)}{\Gamma(\iota)}\le4q^{1/4}.
\end{aligned}
\]
For the second line we interchange the nonnegative sum and integral and use $\sum_{n\le y}n^{-1/2}\le2\sqrt y$ at $y=\sqrt{qu/\pi}$. For the last inequality, Jensen's inequality for the fourth root under the gamma distribution of mean $\iota$ gives $\Gamma(\iota+1/4)/\Gamma(\iota)\le \iota^{1/4}$, with $\iota\le3/4$.

Periodic cancellation gives convergence of the Dirichlet series at $1/2$. For a fixed residue $a$ and $j\ge m$, replace $(a+qj)^{-1/2}$ by the integral of $(a+qx)^{-1/2}$ over $[j-1/2,j+1/2]$. The midpoint error is at most the supremum of the absolute second derivative divided by $24$, hence at most $(j-1/2)^{-5/2}/(32\sqrt q)$. The upper endpoints of the integrated terms cancel in the limit after summation over $a$, since $\sqrt{a+qx}=\sqrt{qx}+O_q(x^{-1/2})$ and $\sum_a\chi(a)=0$ over a period. The lower endpoint gives the radical in \eqref{eq:midpoint}. Finally,
\[
 \sum_{j\ge m}(j-1/2)^{-5/2}\le b^{-5/2}+\int_b^\infty x^{-5/2}\dd x
 =b^{-3/2}(1/b+2/3).
\]
Summing the error over fewer than $q$ residues proves the assertion.
\end{proof}

\subsection{Enclosure of the secondary coefficients}
We now enclose the central values in \eqref{eq:constants}. For the full family we sum the expansion of Lemma~\ref{lem:expansion} over small conductors and bound the rest.

\begin{theorem}\label{thm:compare}
The central values of the signed series satisfy $D^{+}(\psi_{\Esf})>D^{-}(\psi_{\Esf})$ and
\begin{align*}
 512\bigl(2D^{+}(\psi_{\Esf})+D^{-}(\psi_{\Esf})\bigr)&\in[-0.21643029407,-0.21643029117],\\
 1024\bigl(D^{+}(\psi_{\Esf})+D^{-}(\psi_{\Esf})\bigr)&\in[-0.33810212099,-0.33810211748],\\
 2048\bigl(2D^{+}(\psi_{\cE})+D^{-}(\psi_{\cE})\bigr)&\in[-3.73,-3.47],\\
 2048\bigl(D^{+}(\psi_{\cE})+D^{-}(\psi_{\cE})\bigr)&\in[-2.87,-2.71].
\end{align*}
\end{theorem}

Together with Lemma~\ref{lem:negative}, the value $\eta_{\cE}=\zeta(10)^{-1}$ and the enclosure of $\eta_{\Esf}$ in Lemma~\ref{lem:sep}, these intervals give Table~\ref{tab:kappa} by \eqref{eq:constants}. Appendix~\ref{app:table} gives the arithmetic.

\begin{proof}[Proof of Theorem~\ref{thm:compare}]
Lemmas~\ref{lem:square} and \ref{lem:sep} give the squarefree assertions. For the full family we evaluate the two quantities $2048(2D^{+}(\psi_{\cE})+D^{-}(\psi_{\cE}))$ and $2048(D^{+}(\psi_{\cE})+D^{-}(\psi_{\cE}))$ simultaneously. Appendix~\ref{app:global} gives the finite arithmetic.

Fix $(T,\rho)$ and use the twists from \eqref{eq:expansion}. Denote the dyadic entry of Lemma~\ref{lem:small} at $(\rho,z_2)$ by $d_M$. At $3$ write $h_M$ for the factor on the normalized lattice with middle coefficient $3c'$, namely $\mathcal B_3(z_3)$ if $3\in T$ and $\mathcal A_3(z_3)$ otherwise. Put $s_0\coloneqq\chi(-1)$ and
\[
 a_*\coloneqq\frac{2048\,d_M h_M}{3\zeta(9)}.
\]
Here the factor $1/\zeta(9)$ is the product of the primitivity factors in \eqref{eq:subtract}, and the divisor $3$ accounts for the normalized $3c'$ integral. The contribution of $(T,\rho)$ to $2048(2D^{+}(\psi_{\cE})+D^{-}(\psi_{\cE}))$ and to $2048(D^{+}(\psi_{\cE})+D^{-}(\psi_{\cE}))$ is
\[
 L(1/2,\chi)(1-\ind_{\rho=\chi_0}z_2/\sqrt2)
 \prod_{\substack{p\ge5\\p\in T}}\mathcal B_p(z_p)
 \prod_{\substack{p\ge5\\p\notin T}}\mathcal A_p(z_p)
\]
times $(2+s_0)a_*$ and $(1+s_0)a_*$, respectively, because replacing the leading sign $+$ by $-$ multiplies the term in \eqref{eq:expansion} by $\chi(-1)$.

For the product over $p\ge31$ outside $T$, set $t_1\coloneqq31^{-1/2}$ and
\[
 \Sigma\coloneqq\sum_{31\le p\le10^5}p^{-2}+10^{-5}<.0072461,\qquad
 \Sigma'\coloneqq\sum_{31\le p\le10^5}p^{-5/2}+\tfrac23\,10^{-15/2}.
\]
The last summands bound the remaining prime sums by integral comparison. Lemma~\ref{lem:large} puts this product in $[1-3\Sigma/(1-t_1),\exp(3\Sigma'/(1-t_1))]$, by the inequalities $\prod(1-x_p)\ge1-\sum x_p$ for $0\le x_p\le1$ and $1+x_p\le e^{x_p}$. For the principal term all twists are positive, so the sharper interval $[1-3\Sigma,1]$ applies. At $11\le p\le29$ we intersect the enclosures of Lemma~\ref{lem:small} with those of Lemma~\ref{lem:large}. The factors at the primes $p\le29$ outside $T$ have modulus at most one by these two lemmas.

We retain all odd squarefree $n_T\le30000$, including $1$, with all four dyadic characters. For the principal character we enclose $\zeta(1/2)$ by ball arithmetic. For each other character we use \eqref{eq:midpoint} with $m=\max(5,\lceil 40000/n_T\rceil)$, rounding every reciprocal square root and the entire scaled radical $2\sqrt{a+bq}/q$ down to a multiple of $10^{-18}$ by integer square roots. This adds at most $(m+1)q\,10^{-18}$ to the error in Lemma~\ref{lem:theta}.

To bound the omitted terms, put $x_p\coloneqq p^{1/4}b_p$ for odd $p$, where $b_p\coloneqq1/(2p^2(1-p^{-1/2}))$ for $p\ge31$, and for $p\le29$ the number $b_p$ is the bound for $|\mathcal B_p|$ given by Lemma~\ref{lem:small}, replaced for $11\le p\le29$ by $1/(2p^2(1-p^{-1/2}))$ when that is smaller. By Lemmas~\ref{lem:small} and \ref{lem:large}, $b_p$ bounds every selected factor at $p$, and the power $p^{1/4}$ accounts for the odd part of the conductor in Lemma~\ref{lem:theta}. We obtain
\begin{equation}\label{eq:tail}
\begin{aligned}
 \sum_{n_T>30000}\prod_{p\in T}x_p
 &\le \exp\!\left(\frac4{3(10^5)^{3/4}}\right)\prod_{3\le p\le10^5}(1+x_p)
    -\sum_{n_T\le30000}\prod_{p\in T}x_p\\
 &<.00032.
\end{aligned}
\end{equation}
Indeed $x_p\le p^{-7/4}$ beyond $10^5$, and integrating $x^{-7/4}$ from $10^5$ to infinity gives the exponent in this bound.

For each $\rho$ we multiply \eqref{eq:tail} by $4\cond(\rho)^{1/4}\exp(3\Sigma'/(1-t_1))$ and, when $\rho=\chi_0$, by $1+1/\sqrt2$
 for the removed Euler factor. To bound the remaining coefficients we set $h_M=1$, since the factor at $3$ is already accounted for, and we take $s_0=1$ and $z_2=+1$. These choices bound the absolute values for either sign and twist, since the dyadic entries at the positive twist dominate those at the negative twist. We take the upper endpoints of the resulting error bounds.

Adding these bounds to the enclosures of the retained sums gives the two full-family intervals in Theorem~\ref{thm:compare}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Lemmas~\ref{lem:square} and \ref{lem:expansion} we may evaluate the signed series at $s=1/2$ in \eqref{eq:constants}. Proposition~\ref{prop:conversion} then gives the two asymptotic formulas with the stated coefficients. Both periods in \eqref{eq:period} are positive, so Theorem~\ref{thm:compare} gives strict negativity of $\kappa_{+,F}$ and $\kappa_{-,F}$, and hence of $\kappa_{\pm,F}$.

\end{proof}

\section{Truncation by conductor}\label{sec:grh}
We estimate the sum of the absolute values of the terms in \eqref{eq:expansion} beyond a variable conductor cutoff. The selected local factors are $O(p^{-2})$, so the strength of the estimate depends on the bound used for the central $L$-value.

We use the Riemann hypothesis for Dirichlet $L$-functions. For a primitive Dirichlet character of positive conductor, every zero other than the integral trivial zeros lies on $\Re s=1/2$, and in particular there is no zero on $\Re s=1$. The assertion in the open strip is the specialization of \cite[Corollary 1.2]{ERH} to finite-order Hecke characters over $\Q$. The primitive Dirichlet statement accompanying that corollary also includes nonvanishing on the line $\Re s=1$. See also the announcement \cite{Alpoge}, the shorter proof \cite{Sernau} and the verification records \cite{Sutherland}. In \cite{Sernau} the half-plane assertion gives nonvanishing for $\Re s>1/2$ for all the nonprincipal characters used below.

\begin{lemma}\label{lem:grh}
At $s=1/2$ the sum of the absolute values of the terms of \eqref{eq:expansion} with $n_T>Y_0$ is $O_\eps(Y_0^{-1+\eps})$ for every $\eps>0$. With the elementary estimate of Lemma~\ref{lem:theta} alone the bound is $O_\eps(Y_0^{-3/4+\eps})$.
\end{lemma}

\begin{proof}
For $Y_0\ge1$ only nonprincipal characters occur in the tail. By Lemma~\ref{lem:theta} they are primitive of conductor $q=\cond(\rho)n_T$. Removing the Euler factor at $2$ when $\rho=\chi_0$ introduces a bounded multiplier. Let $r\in\{0,1\}$ be the parity as in Lemma~\ref{lem:theta}, and put
\[
 \mathcal C\coloneqq\frac q\pi\left(\frac14+\frac r2\right).
\]
For $\log\log\mathcal C\ge10$, Chandee's general bound \cite[(2)--(6), Corollary 1.1]{Chandee} gives
\[
 \log|L(1/2,\chi)|\le
 \frac{23\log\mathcal C}{25(\log\log\mathcal C)^2}
 +\frac{3\log\mathcal C}{8\log\log\mathcal C}.
\]

We check the hypotheses of the corollary for both parities, since the Dirichlet example there treats even characters. The degree-one Euler parameter $\chi(p)$ has modulus at most one and has modulus one away from the conductor. This gives the Ramanujan bound and absolute convergence for $\Re s>1$. The completion in Lemma~\ref{lem:theta} has gamma shift $r$ and differs from Chandee's normalization only by a constant independent of $s$. The split Mellin integral is entire and satisfies the self-dual functional equation. It has order at most one, since on $|s|\le R$ each half is bounded by a constant depending on $q$ times an integral of the form $\int_1^\infty e^{-\pi t/q}t^{(R+1+r)/2}\dd t$, of growth at most $\exp(O_q(R\log R))$ by the gamma bound. The Riemann hypothesis for Dirichlet $L$-functions gives the required critical-line assertion and nonvanishing on $\Re s=1$. Reflection gives nonvanishing of the completion on $\Re s=0$ as well.

The bound is automatic when the central value vanishes. Otherwise its right-hand side is $o(\log q)$, so after absorbing the bounded range we have $L(1/2,\chi)\ll_\eps q^\eps$. By Lemmas~\ref{lem:expansion}--\ref{lem:large}, the product outside $T$ is uniformly bounded and each selected odd factor is $O(p^{-2})$. Hence a term of \eqref{eq:expansion} is
\[
 \ll_\eps C_0^{\omega(n_T)} n_T^{-2+\eps},
\]
where $C_0$ is fixed and $\omega(n_T)$ counts distinct prime factors. For every $\eps>0$ we have $C_0\le p^\eps$ except at finitely many primes, so $C_0^{\omega(n_T)}\ll_\eps n_T^\eps$. Each odd squarefree integer occurs for just one $T$ and four choices of $\rho$. Summing over $n_T>Y_0$ and taking the two exponent losses arbitrarily small proves the first bound. Using $q^{1/4}$ in place of $q^\eps$ gives the second.
\end{proof}

For real nonprincipal characters the Euler product is positive on the real axis for $s>1$. Nonvanishing on $s>1/2$ and continuity at the center therefore give $L(1/2,\chi)\ge0$, with equality possible at a central zero. We may intersect enclosures for these values with $[0,\infty)$, but not the enclosure for the principal value $\zeta(1/2)$. The signs of the other factors in \eqref{eq:expansion} still matter.

The numerical enclosures in Section~\ref{sec:full} use the explicit bound \eqref{eq:tail} and Lemma~\ref{lem:theta}, independently of the implicit constant and the large threshold in the asymptotic argument. The squarefree series has just four characters and hence no conductor tail. In the full family the conductor cutoff is separate from the errors in the local integrals, Euler products, finite arithmetic and summation over progressions. It is also independent of the height error in \eqref{eq:sharp}. Neither that estimate nor Lemma~\ref{lem:den} requires the Riemann hypothesis for Dirichlet $L$-functions, and the height exponent retains the $+\eps$ loss of \cite[Theorem 8.1]{ST}.

\section{Comparison with data}\label{sec:data}
We compare the coefficients with the Selmer groups of the curves of small height, first in our own computation and then in the database of Balakrishnan, Ho, Kaplan, Spicer, Stein and Weigandt.

\subsection{Curves of height below $1.8\cdot10^9$}
We computed $s_2(E)$ for all $25{,}007{,}672$ short-primitive curves $E_{A,B}$ with $\Ht(E_{A,B})<1.8\cdot10^9$, with the function \texttt{ellrank} of PARI/GP 2.19.1 \cite{PARI}, whose class group computations assume the generalized Riemann hypothesis. On the $1{,}279$ of these curves that also lie in the LMFDB \cite{LMFDB}, the results agree with the Selmer ranks recorded there. Figure~\ref{fig:experiment} shows $X^{1/12}$ times the excess over $3$ of the mean of $s_2(E)$ on $F_X^\delta$, which tends to $\kappa_{\delta,F}$ by \eqref{eq:mean}. At $X=1.8\cdot10^9$ the values, with one standard error of the sample mean scaled by $X^{1/12}$, are as follows.
\begin{center}\small
\begin{tabular}{l|ccc}
 & $\delta=+$ & $\delta=-$ & $\delta=\pm$\\\hline
 $\kappa_{\delta,\cE}$ & $-2.31\pm0.09$ & $-2.53\pm0.08$ & $-2.48\pm0.08$\\
 data, $\cE$ & $-2.230\pm0.005$ & $-2.517\pm0.003$ & $-2.459\pm0.003$\\\hline
 $\kappa_{\delta,\Esf}$ & $-1.97557705$ & $-2.18147326$ & $-2.14029402$\\
 data, $\Esf$ & $-1.958\pm0.010$ & $-2.182\pm0.005$ & $-2.137\pm0.005$
\end{tabular}
\end{center}

For all curves the three values lie inside the enclosures of Table~\ref{tab:kappa}. In the squarefree family the values for $\delta=-$ and $\delta=\pm$ agree with $\kappa_{\delta,\Esf}$ to within one standard error, and the value for $\delta=+$ lies $1.8$ standard errors above $\kappa_{+,\Esf}$ and is still moving toward it. The ordering of Corollary~\ref{cor:ordering} is visible: the squarefree curves of negative discriminant have the more negative coefficient at every height shown. Theorem~\ref{thm:main} bounds the remaining drift in $X^{1/12}(\text{mean}-3)$ by $O_\eps(X^{-1/3804+\eps})$, and the slow approach of the curves to their limits is consistent with a next term smaller than the secondary term by a fixed power of $X$.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{figures/experiment.pdf}
\caption{$X^{1/12}$ times the excess over $3$ of the mean of $s_2(E)$ on $F_X^\delta$, for all short-primitive curves of height below $1.8\cdot10^9$, for $F=\cE$ (left) and $F=\Esf$ (right); each curve is labelled by $\delta$ at its right end. The light bands around the curves are two standard errors. The dashed lines mark $\kappa_{\delta,F}$; for $F=\cE$ they mark the centers of its enclosures, which are the horizontal bands.}\label{fig:experiment}
\end{figure}

\subsection{The database of elliptic curves}
Balakrishnan, Ho, Kaplan, Spicer, Stein and Weigandt computed the $2$-Selmer groups of all elliptic curves over $\Q$ of height below $2.7\cdot10^{10}$ \cite{BHKSSW}. From their database we computed, for each family $F$ and each sign $\delta\in\{+,-\}$ of the discriminant, the running quantity
\[
 R_{\delta,F}(X)\coloneqq\frac{1}{X^{3/4}}\Bigl(\sum_{E\in F_X^\delta}s_2(E)-3\#F_X^\delta\Bigr).
\]
By \eqref{eq:sum}, $R_{\delta,F}(X)=C^{(2)}_{\delta,F}+O_\eps(X^{-1/3804+\eps})$. Figure~\ref{fig:running} shows $R_{\delta,F}(X)$ against $X$ together with these limits. The following table compares $C^{(2)}_{\delta,F}=c_{\delta,F}\kappa_{\delta,F}$, computed from Table~\ref{tab:kappa} in Appendix~\ref{app:table}, with $R_{\delta,F}(X)$ at the largest height of the database, $X\approx2.7\cdot10^{10}$. We read these values from the right ends of the plotted curves, and for $\delta=\pm$ we add the two signs, since $R_{\pm,F}=R_{+,F}+R_{-,F}$.
\begin{center}\small
\begin{tabular}{l|ccc}
 & $\delta=+$ & $\delta=-$ & $\delta=\pm$\\\hline
 $C^{(2)}_{\delta,\Esf}$ & $-0.05370962$ & $-0.23722913$ & $-0.29093875$\\
 $R_{\delta,\Esf}(X)$ & $-0.05368$ & $-0.23727$ & $-0.29095$\\\hline
 $C^{(2)}_{\delta,\cE}$ & $[-0.2315,-0.2152]$ & $[-1.0069,-0.9507]$ & $[-1.2383,-1.1660]$\\
 $R_{\delta,\cE}(X)$ & $-0.2199$ & $-0.9790$ & $-1.1989$
\end{tabular}
\end{center}

In the squarefree family the data agree with the constants to within $5\cdot10^{-5}$, and for all curves they lie inside the enclosures. Theorem~\ref{thm:main} bounds the difference $R_{\delta,F}(X)-C^{(2)}_{\delta,F}$ only by $O_\eps(X^{-1/3804+\eps})$, a saving that is invisible at these heights, so the observed agreement is much closer than the error term guarantees.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{figures/running.pdf}
\caption{The running quantity $R_{\delta,F}(X)$ in the database of \cite{BHKSSW}, for $F=\cE$ (left) and $F=\Esf$ (right); each curve is labelled by $\delta$ at its right end, and $R_{\pm,F}=R_{+,F}+R_{-,F}$. The dashed lines mark $C^{(2)}_{\delta,F}$; for $F=\cE$ they mark the centers of its enclosures, which are the horizontal bands.}\label{fig:running}
\end{figure}
\clearpage

\appendix
\section{The real constants}\label{sec:period}
We reduce the real periods to integrals in one variable. For positive discriminant we evaluate the integral exactly. For negative discriminant we obtain a rigorous numerical enclosure by integrating over the whole height box and subtracting the positive contribution.

Write $\widetilde\Omega(I,J)\coloneqq\Omega(E^{I,J})+\Omega(E^{I,-J})$. Since $P_{I,-J}(-x)=-P_{I,J}(x)$, reflection gives
\[
 \widetilde\Omega(I,J)=\int_{\R}|P_{I,J}(x)|^{-1/2}\dd x.
\]
\begin{lemma}\label{lem:positive}
We have $C^{+}_{3/4}=128/5$ and
\begin{equation}\label{eq:boundary}
 C^{-}_{3/4}=\frac83\int_{-1}^1\widetilde\Omega(u,2)\dd u+\frac49\int_{-2}^2\widetilde\Omega(-1,v)\dd v.
\end{equation}
The only singularity in these two boundary integrals is logarithmic at $u=1$.
\end{lemma}

\begin{proof}
The substitution $x\mapsto\beta x$ gives
\[
 \widetilde\Omega(\beta^2I,\beta^3J)=\beta^{-1/2}\widetilde\Omega(I,J)\qquad(\beta>0).
\]
We split the height box according to which coordinate attains the maximum in $\Ht(I,J)$. Where $|I|^3>J^2/4$, write $(I,J)=(\pm\beta^2,\beta^3v)$ with $0<\beta<1$ and $|v|<2$. The absolute Jacobian is $2\beta^4$, and the sign chosen for $I$ is the sign of $\Delta$. Where $|I|^3<J^2/4$, write $(I,J)=(\beta^2u,\pm2\beta^3)$ with $0<\beta<1$ and $|u|<1$. Here the absolute Jacobian is $6\beta^4$ and the discriminant is negative for either choice of sign. Since $\widetilde\Omega$ is even in $J$ and $\int_0^1\beta^{7/2}\dd\beta=2/9$, we obtain \eqref{eq:boundary} and
\[
 C^{+}_{3/4}=\frac49\int_{-2}^2\widetilde\Omega(1,v)\dd v.
\]

On the face $J=2$, putting $t=3x$ gives the polynomial
\[
 t^3-3ut-2=(t+1)^2(t-2)+3(1-u)t.
\]
Near $t=-1$ the summands have the same sign for $u\le1$, so the absolute value is comparable to $(t+1)^2+1-u$. Integrating its inverse square root gives logarithmic growth as $u\to1^-$. In particular, after $u=1-s^2$ the integrand $2s\widetilde\Omega(1-s^2,2)$ extends continuously by zero at $s=0$. At all other roots the derivative is nonzero, so using the polynomial value as local variable gives a locally bounded integral. There are no multiple roots on the face $I=-1$, and the tails at infinity are uniformly integrable by cubic growth.

For the positive period, reflection in $v$ reduces the boundary integral to twice the integral of $\Omega(1,v)$. Integrating first in $v$ on the region $27x^3-9x-v>0$ gives a difference of square roots of positive parts. Since
\[
 27x^3-9x\pm2=(3x\pm2)(3x\mp1)^2,
\]
we obtain
\[
\begin{aligned}
 \frac{1}{4\sqrt{27}}\int_{-2}^2\widetilde\Omega(1,v)\dd v
 &=\int_{-2/3}^{2/3}|3x-1|\sqrt{3x+2}\dd x\\
 &\quad+\int_{2/3}^\infty\!\bigl((3x-1)\sqrt{3x+2}-(3x+1)\sqrt{3x-2}\bigr)\dd x.
\end{aligned}
\]
The first integral is $\frac13\int_0^4|z-3|\sqrt z\dd z=8\sqrt3/5-16/15$. For the second, put $z_\pm\coloneqq3x\pm2$. An antiderivative is
\[
 \frac2{15}(z_+^{5/2}-z_-^{5/2})-\frac23(z_+^{3/2}+z_-^{3/2}).
\]
Its value at $2/3$ is $-16/15$, and the binomial expansion gives limit zero at infinity. The second integral is therefore $16/15$. Restoring the factor $4\sqrt{27}$ gives the boundary integral $288/5$ and hence $C^{+}_{3/4}=128/5$.
\end{proof}

\begin{lemma}\label{lem:negative}
In the convention of \eqref{eq:period},
\begin{equation}\label{eq:periodbound}
 \left|C^{-}_{3/4}-72.3812422772853812234122099765\right|<10^{-28}.
\end{equation}
\end{lemma}

\begin{proof}
We first integrate $\widetilde\Omega$ over the entire box $|I|<1$, $|J|<2$. Substitution of $t=3x$ gives the measure $\sqrt3\,|t^3-3It-J|^{-1/2}\dd t$. By Tonelli's theorem we may integrate first in $J$ and then in $I$, using $\frac43|w|^{3/2}$ as a second primitive of $|w|^{-1/2}$. The factor from the change of variable in $I$ is $1/(3t)$ for $t>0$. Reflection of $(t,J)$ to $(-t,-J)$ gives twice the integral for $t>0$. Write $\Xi_i=\Xi_i(t)$ for the four values of $t^3-3It-J$ at the corners of the box, in the order
\[
\begin{aligned}
 \Xi_1(t)&\coloneqq t^3+3t+2,& \Xi_2(t)&\coloneqq t^3+3t-2,\\
 \Xi_3(t)&\coloneqq(t-1)^2(t+2),& \Xi_4(t)&\coloneqq(t+1)^2(t-2).
\end{aligned}
\]
The integral over the box is therefore
\[
 C^{+}_{3/4}+C^{-}_{3/4}=\frac{8\sqrt3}{9}\int_0^\infty \Upsilon(t)\dd t,\qquad
 \Upsilon(t)\coloneqq\frac{|\Xi_1|^{3/2}-|\Xi_2|^{3/2}-|\Xi_3|^{3/2}+|\Xi_4|^{3/2}}{t}.
\]

We remove the singularities of the individual radicals before approximating the integral. Let
\[
 t_0\coloneqq(1+\sqrt2)^{1/3}-(1+\sqrt2)^{-1/3}
\]
be the unique positive zero of $\Xi_2$. We parametrize the four intervals with endpoints $0,t_0,1,2,3$ by $0\le s\le1$, using in order
\[
 t=t_0(1-s^2),\qquad t=t_0+(1-t_0)s^2,\qquad t=2-s^2,\qquad t=2+s^2.
\]
We always take the absolute Jacobian. On the first two intervals we use
\[
 \Xi_2=(t-t_0)(t^2+t_0t+t_0^2+3)
\]
to extract a factor $s$ from $\sqrt{|\Xi_2|}$. In $\sqrt{\Xi_3}=|t-1|\sqrt{t+2}$ the sign of $t-1$ is fixed on each interval. On the last two intervals we also have $\sqrt{|\Xi_4|}=(t+1)\sqrt{|t-2|}=(t+1)s$.

At zero and infinity the cancellation in $\Upsilon$ is best expressed by divided differences. For $g(x)\coloneqq x^{3/2}$ and nonnegative $a,b,c$, cancellation gives
\[
\begin{aligned}
 g[a^2,b^2]&=\mathcal D_1(a,b)\coloneqq\frac{a^2+ab+b^2}{a+b},\\
 g[a^2,b^2,c^2]&=\mathcal D_2(a,b,c)\coloneqq\frac{ab+ac+bc}{(a+b)(b+c)(a+c)}
\end{aligned}
\]
whenever the displayed denominators are nonzero, with repeated positive arguments interpreted by continuity. On $[0,t_0]$ take $a,b,c,d$ to be the square roots of $|\Xi_1|,|\Xi_2|,|\Xi_3|,|\Xi_4|$, respectively. Since $\Xi_2,\Xi_4\le0$ and $\Xi_1-\Xi_3=\Xi_2-\Xi_4=6t$, we have $a^2-c^2=d^2-b^2=6t$. The quotient at the origin thus has the regular expression
\[
 \Upsilon(t)=6\bigl(\mathcal D_1(a,c)+\mathcal D_1(d,b)\bigr).
\]

For $t\ge3$ all four corner values are positive. The identities $\Xi_1-\Xi_2=\Xi_3-\Xi_4=4$ give
\[
 t\Upsilon(t)=4\bigl(g[\Xi_1,\Xi_2]-g[\Xi_3,\Xi_4]\bigr).
\]
Inserting $g[\Xi_2,\Xi_3]$ between these two divided differences and using $\Xi_1-\Xi_3=\Xi_2-\Xi_4=6t$ yields
\[
 \Upsilon(t)=24\bigl(g[\Xi_1,\Xi_2,\Xi_3]+g[\Xi_2,\Xi_3,\Xi_4]\bigr).
\]
Put $t=u^{-2}$ with $u=s/\sqrt3$ and $0\le s\le1$. Let $a',b',c',d'$ be the positive square roots of $\Xi_i/t^3$ for $i=1,2,3,4$, respectively. Their squares, in order, are
\[
 1+3u^4+2u^6,\quad 1+3u^4-2u^6,\quad
 1-3u^4+2u^6,\quad 1-3u^4-2u^6.
\]
The function $\mathcal D_2$ is homogeneous of degree $-1$ in its three arguments. The resulting factor $t^{-3/2}=u^3$ cancels the power of $u$ in $|\dif t/\dif s|=2u^{-3}/\sqrt3$. Thus the transformed integrand is
\[
 \frac{48}{\sqrt3}\bigl(\mathcal D_2(a',b',c')+\mathcal D_2(b',c',d')\bigr),
\]
which accounts for the entire infinite interval without truncation.

For each of the five integrals we divide $[0,1]$ into $64$ equal subintervals. On each we set $s=m+h_{\rm int}x$, where $m$ is the midpoint and $h_{\rm int}\coloneqq1/128$ is the half-length. The interval calculation in Appendix~\ref{app:period} checks on the complex square $|\Re x|,|\Im x|\le4$ that every remaining square-root argument has positive real part, every denominator enclosure excludes zero and the absolute value of the transformed integrand is bounded by $10^6$. The integrand is consequently holomorphic on a neighborhood of $|x|\le4$. By Cauchy's integral formula its degree-$k$ Taylor coefficient in $x$ has modulus at most $10^6/4^k$.

We retain the powers $k<72$. Integration on $[-1,1]$ with measure $h_{\rm int}\dd x$ gives weight $1/(64(k+1))$ for even $k$ and zero for odd $k$. The total length in $s$ is one for each of the five integrals, so summing the geometric remainder bounds the integrated error by
\[
 5\cdot10^6\sum_{k\ge72}4^{-k}=\frac{5\cdot10^6\cdot4}{3\cdot4^{72}}.
\]
We add this error before multiplying by $8\sqrt3/9$ and subtracting $128/5$ from Lemma~\ref{lem:positive}. Apart from integers and exact rationals, the inputs are roots enclosed in balls. The resulting enclosure for $C^{-}_{3/4}$ before widening is
\[
 72.381242277285381223412209976521001774\ \pm\ 7.04\cdot10^{-37}.
\]
Comparison with an enclosure of the decimal center in \eqref{eq:periodbound}, rather than a binary floating-point approximation to it, proves the claim.
\end{proof}

\section{Finite calculations}\label{sec:code}
We give the finite calculations for the local densities, the real period and
the enclosures of the secondary constants.  We use exact integer or rational
arithmetic for the residue counts and the squarefree products.  For the
remaining bounds we use real and complex balls, so that each arithmetic
operation encloses its exact result \cite{Johansson}.  We specify the
truncation order separately for power series.  We convert endpoints to
floating point only for display and use the original enclosures in all comparisons.

The calculations below are independent except where an input file is specified. All assertions are to be evaluated. The computational specifications are
\begin{center}
\begin{tabular}{ll}
Residue enumeration & \texttt{C}\\
Dyadic subdivision & \texttt{GNU C++20, -O3 -include cassert}\\
Other calculations & \texttt{Python 3, SymPy, Python-FLINT 0.9.0 (Arb)}.
\end{tabular}
\end{center}

\subsection{Enumeration modulo 128}\label{app:seven}
We count the soluble coefficient tuples of each multiplicity in Lemma~\ref{lem:seven}.
For a fixed leading residue $a=2^n u\bmod 128$, we first count all tuples $(b,c,d,e)$
satisfying $16\mid I$ and $J\equiv64\pmod{128}$.  Among these we test
solubility in the two projective charts and count the passing directions
at distances one through four.  The multiplicity $m_2$ is one plus the sum
of the two chart counts.  Reduction of unsigned arithmetic by the indicated
powers of two preserves the required residues even on overflow, and all
counts fit in a signed $32$-bit integer.

The first four columns of the output give $n$, the odd part
$u$, the residue $a$ and the number of eligible tuples.  The row $n=7$
represents $a=0$.  Each subsequent pair $m:N$ gives the nonzero count $N$
of eligible soluble tuples with $m_2=m$.  Dividing $N$ by $2^{15}$ gives
the corresponding table entry.

\begin{certificate}
#include <stdio.h>
typedef unsigned int uint;
int square[128];
int points(uint aa,uint bb,uint cc,uint dd,uint ee,int step){
  for(uint arg=0;arg<128;arg+=step)
    if(square[(aa+arg*(bb+arg*(cc+arg*(dd+arg*ee))))&127])return 1;
  return 0;
}
int count(uint aa,uint bb,uint cc,uint dd,uint ee,int step){
  int tally=0;
  for(uint modulus=2;modulus<=16;modulus*=2)
    for(uint arg=0;arg<modulus;arg+=step){
      uint value=aa+arg*(bb+arg*(cc+arg*(dd+arg*ee)));
      uint derivative=bb+arg*(2*cc+arg*(3*dd+4*arg*ee));
      if(value%(modulus*modulus)==0 && derivative%modulus==0)tally++;
    }
  return tally;
}
int main(){
  for(uint arg=0;arg<128;arg++)square[arg*arg%128]=1;
  for(int val=0;val<=7;val++)for(int unit=1;unit<8 && (unit<<val)<=128;unit+=2){
    uint aa=(unit<<val)%128;
    long histogram[47]={0},total=0;
    for(uint bb=0;bb<128;bb++)for(uint cc=0;cc<128;cc++)for(uint dd=0;dd<128;dd++){
      uint base=cc*cc-3*bb*dd, init=9*bb*cc*dd-27*aa*dd*dd-2*cc*cc*cc;
      if(base%4)continue;
      for(uint ee=0;ee<128;ee++){
        if((base+12*aa*ee)%16 || (init+ee*(72*aa*cc-27*bb*bb))%128!=64)continue;
        total++;
        if(!points(aa,bb,cc,dd,ee,1) && !points(ee,dd,cc,bb,aa,2))continue;
        histogram[1+count(aa,bb,cc,dd,ee,1)+count(ee,dd,cc,bb,aa,2)]++;
      }
    }
    printf("%d %d %u %ld",val,unit,aa,total);
    for(int idx=1;idx<=46;idx++)if(histogram[idx])printf(" %d:%ld",idx,histogram[idx]);
    printf("\n");fflush(stdout);
  }
}
\end{certificate}

\subsection{Squarefree products}\label{app:sqbound}
We enclose the four summands of \eqref{eq:square} for $\sigma=+1$ in
the order $\chi_0,\chi_{-4},\chi_8,\chi_{-8}$.  In each row we multiply
intervals for the central $L$-value with the factor at two removed, the
dyadic coefficient and the product over odd primes.  By
Lemma~\ref{lem:sep} the respective radii are $10^{-11}$, $10^{-20}$ and
$6\cdot10^{-10}$.  The character values in each row correspond to the residue
classes $1,3,5,7\bmod 8$. We retain $N_1=10^7$ terms of each progression
before applying the integral and endpoint corrections, and we sieve the
primes up to $P_0=10^{10}$ in segments.  The five products and the four
progression sums are computed in parallel.  The last lines enclose
$\eta_{\Esf}$ as in Lemma~\ref{lem:sep}.

To obtain the two signed quantities we multiply each row by
$512(2+\chi(-1))$ or $1024(1+\chi(-1))$ before summing.

\begin{certificate}
from fractions import Fraction as F
from math import isqrt
from itertools import compress
from multiprocessing import Pool
S=10**20
P0=10**10
N1=10**7
def primes(n,seg=10**8):
    r=isqrt(n); b=bytearray([1])*(r+1); b[0]=b[1]=0
    for i in range(2,isqrt(r)+1):
        if b[i]: b[i*i::i]=bytes(len(range(i*i,r+1,i)))
    small=[i for i in range(r+1) if b[i]]
    lo=0
    while lo<=n:
        hi=min(lo+seg,n+1); s=bytearray([1])*(hi-lo)
        for q in small:
            st=max(q*q,(lo+q-1)//q*q)
            if st<hi: s[st-lo::q]=bytes(len(range(st,hi,q)))
        if lo==0:
            s[0]=0
            if hi>1: s[1]=0
        yield from compress(range(lo,hi),s)
        lo=hi
rows=[(1,1,1,1),(1,-1,1,-1),(1,-1,-1,1),(1,1,-1,-1)]
def odd(row):
    value=S
    for p in primes(P0):
        if p<3: continue
        s=isqrt(p*S*S); c=row[p%8//2]
        if p==3: value=value*(p-1)*(p*p*S-c*s)//(p**4*S)
        else: value=value*(((p-1)*p**3+(p-1)**3)*p*S*S-c*(p-1)*s*p*S-(p-1)**2*s*s)//(p**5*S*S)
    return F(value,S)
def eta(_):
    value=S
    for p in primes(P0):
        if p>3: value=value*(p**3-2*p+1)//p**3
    return F(value,S)
def progression(r,h=8):
    n=h*N1+r
    total=sum(isqrt(j*S*S)*S//j for j in range(r,n,h))
    rt=F(isqrt(n*S*S),S)
    return F(total,S*S)-2*rt/h+rt/(2*n)
if __name__=="__main__":
    with Pool(9) as pool:
        prods=pool.map_async(odd,rows); et=pool.map_async(eta,[0]); vals=pool.map_async(progression,(1,3,5,7))
        prods,et,vals=prods.get(),et.get()[0],vals.get()
    def enc(x,err): return x-err,x+err
    def mul(x,y):
        pts=[a*b for a in x for b in y]; return min(pts),max(pts)
    coeff=[(37+11*F(isqrt(2*S*S),S))/16384,F(7,16384),F(1,8192),F(1,8192)]
    def entry(row,c,pr):
        L=sum(x*y for x,y in zip(row,vals))
        return mul(mul(enc(L,F(1,10**11)),enc(c,F(1,S))),enc(pr,F(6,10**10)))
    blocks=[entry(r,c,pr) for r,c,pr in zip(rows,coeff,prods)]
    def combine(a,b):
        return tuple(sum(a*(b+r[-1])*v[j] for r,v in zip(rows,blocks)) for j in (0,1))
    for x,(lo,hi) in zip((combine(512,2),combine(1024,1)),((F("-0.21643029407"),F("-0.21643029117")),(F("-0.33810212099"),F("-0.33810211748")))):
        print(float(x[0]),float(x[1]))
        assert lo<x[0]<=x[1]<hi
    elo,ehi=et*(1-F(2,P0))/3,(et+F(P0,S))/3
    print(float(elo),float(ehi))
    assert F("0.28030876729")<elo<=ehi<F("0.28030876739")
\end{certificate}

\subsection{Small-prime checks}\label{app:reg}
We compare the two $3$-adic slices of Lemma~\ref{lem:raw} by direct
enumeration. For each $a\in\{1,2,3,6,0\}$ we run both tests over the same
$9^4$ tuples $(b,c,d,e)$ modulo $9$. The first test requires $9\nmid\Delta$,
whereas the second requires $3\mid c$ and $3\nmid 4ae-bd$. For example,
when $a=1$, the respective counts are $5022$ and $1458$.
At two we evaluate both the polynomial
part and the geometric tail of \eqref{eq:seven} at $t=1/2$ to check the
ordinary mass $D_2^{\mathrm{sf}}(\chi_0,1/2)/2=3/4096$.

\begin{certificate}
from itertools import product
from fractions import Fraction as F
for a,expected in [(1,(5022,1458)),(2,(5022,1458)),(3,(4536,972)),
                   (6,(4536,972)),(0,(3564,972))]:
    raw=scaled=0
    for b,c,d,e in product(range(9),repeat=4):
        I=12*a*e-3*b*d+c*c
        J=72*a*c*e+9*b*c*d-27*a*d*d-27*e*b*b-2*c**3
        raw+=((4*I**3-J**2)//27)%9!=0
        scaled+=c%3==0 and (4*a*e-b*d)%3!=0
    assert (raw,scaled)==expected
t=F(1,2)
dy=(160+78*t+331*t**2+211*t**3+489*t**4+253*t**5+525*t**6+333*t**7/(1-t))/245760
assert dy/2==F(3,4096)
\end{certificate}

We also check the expansion of $r_p(x)$ for $p>3$ at $x=p^{-1/2}$ in powers of $x$
and enumerate the tuples modulo $p^2$ for $p=3,5$.  In the order
$a=1,2,p,p^2$ the proportions satisfying $p^2\nmid\Delta$ are
\[
  \frac1{81}(62,62,56,44)\quad(p=3),\qquad
  \frac1{625}(564,564,544,464)\quad(p=5).
\]
The next column gives the proportions after imposing short-pair
integrality.  For the last column we count every passing direction at
distance one in \eqref{eq:transport}, including the direction at infinity
when $p^2\mid a$ and $p\mid b$. A fixed tuple $(b,c,d,e)$ can admit
several such directions, so the average over all tuples is $\mathbb E C_1$, not the
probability that $m_p>1$.

\begin{certificate}
from fractions import Fraction as F
from itertools import product
from sympy import symbols, expand
x = symbols('x')
Q = x**2
P = 1-Q
R = P+Q*P**3-Q**2*P*x-Q*P**2*x**2
assert expand(R) == 1-4*x**4-x**5+5*x**6+x**7-2*x**8
for p in (3,5):
    for a in (1,2,p,p*p):
        raw = short = centers = 0
        mod = p*p
        for b,c,d,e in product(range(mod), repeat=4):
            I = 12*a*e-3*b*d+c*c
            J = 72*a*c*e+9*b*c*d-27*a*d*d-27*e*b*b-2*c**3
            delta = (4*I**3-J*J)//27
            raw += int(delta%mod != 0)
            short += int(delta%mod != 0 and (p != 3 or (I%3 == 0 and J%27 == 0)))
            centers += int(a%mod == 0 and b%p == 0)
            for t in range(p):
                if ((((a*t+b)*t+c)*t+d)*t+e)%mod == 0 and (((4*a*t+3*b)*t+2*c)*t+d)%p == 0:
                    centers += 1
        print(p,a,*(F(num,mod**4) for num in (raw,short,centers)))
\end{certificate}

\subsection{Real integration}\label{app:period}
We integrate the five transformed pieces of Lemma~\ref{lem:negative}
at $240$ bits of precision.  On each of the
$64$ subintervals of a piece, write $s=m+h_{\rm int}x$ with midpoint $m$ and
half-length $h_{\rm int}=1/128$. We check the square-root arguments and the bound
$10^6$ for the integrand on the complex square
$|\Re x|,|\Im x|\le4$.  We use the
truncation order $72$ for the Taylor series in $x$.

Integration over $-1\le x\le1$ gives weight $1/(64(k+1))$ to the
coefficient of each even degree $k$ and zero to each odd degree.  We
enlarge the sum by the error bound $5\cdot10^6\cdot4/(3\cdot4^{72})$
before multiplying by $8\sqrt3/9$ and subtracting $C^{+}_{3/4}=128/5$ to
isolate $C^{-}_{3/4}$.

\begin{certificate}
from flint import arb, acb, arb_series, ctx
ctx.prec, ctx.cap = 240, 72
cube = (1+arb(2).sqrt()).root(3)
rho = cube-1/cube
def root(value):
    if isinstance(value, acb):
        assert value.real > 0
    return value.sqrt()
def first(left,right):
    return (left*left+left*right+right*right)/(left+right)
def second(left,mid,right):
    return (left*mid+left*right+mid*right)/((left+mid)*(left+right)*(mid+right))
def integrand(part,s):
    if part == 4:
        u = s/arb(3).sqrt()
        p,q = 3*u**4,2*u**6
        a,b,c,d = [root(value) for value in (1+p+q,1+p-q,1-p+q,1-p-q)]
        return 48*(second(a,b,c)+second(b,c,d))/arb(3).sqrt()
    if part == 0:
        t = (1-s*s)*rho
        jac = 2*s*rho
    elif part == 1:
        t = s*s*(1-rho)+rho
        jac = 2*s*(1-rho)
    else:
        t = 2+(2*part-5)*s*s
        jac = 2*s
    a = root(t**3+3*t+2)
    if part < 2:
        b = s*root((t*t+t*rho+rho*rho+3)*(rho if part==0 else 1-rho))
        c = (1-t)*root(t+2)
        d = (1+t)*root(2-t)
    else:
        b = root(t**3+3*t-2)
        c = (t-1)*root(t+2)
        d = (1+t)*s
    if part == 0:
        return jac*6*(first(a,c)+first(d,b))
    return jac*(a**3-b**3-c**3+d**3)/t
count,degree = 64,ctx.cap
half = arb(1)/(2*count)
wide = arb(0,4*half)
total = arb(0)
for part in range(5):
    for index in range(count):
        center = (2*index+1)*half
        bound = abs(integrand(part,acb(center+wide,wide)))
        assert bound < 10**6
        poly = integrand(part,arb_series([center,half]))
        total += sum(poly[k]/(k+1) for k in range(0,degree,2))/count
error = arb(5)*10**6*4/(3*4**degree)
answer = (total+arb(0,error))*8*arb(3).sqrt()/9-arb(128)/5
print(answer)
assert abs(answer-arb('72.3812422772853812234122099765')) < arb('1e-28')
\end{certificate}

\subsection{Subdivision at two and at odd primes}\label{app:subdivision}
We compute the local factors of Lemma~\ref{lem:small} by subdividing
affine lattices in the five coefficients.  At two we test solubility,
count the transporters and impose $16\mid I$ and $64\mid J$.  After $b$ binary subdivisions
a cell has measure $2^{-b}$, so we count it in units of $2^{-56}$ with
integer weight $2^{56-b}$.  The two residues of $I$ and $J$ occupy
disjoint bit fields, bitwise exclusive or locates the lowest differing
bit, and all unsigned operations take place modulo $2^{64}$ with a check
on each requested precision.  We distinguish cells on which all tests are
complete from those still unresolved after $56$ subdivisions.

The argument is \texttt{56} and the output file is \texttt{dyadic.dat}.  Each row records
the indicator of an unresolved cell, the current multiplicity,
the leading valuation truncated at the projection precision $h_a$, the number
of known unit bits, their residue and the aggregate integer weight.

\begin{certificate}
#include <bits/stdc++.h>
using namespace std;
using num=uint64_t;
using row=array<num,5>;
using box=array<row,6>;
row add(row left,row right){for(int pos=0;pos<5;pos++)left[pos]+=right[pos];return left;}
int val(num arg){return arg?__builtin_ctzll(arg):64;}
num inv(row form){auto [aa,bb,cc,dd,ee]=form;return ((12*aa*ee-3*bb*dd+cc*cc)&15)+16*((72*aa*cc*ee+9*bb*cc*dd-27*aa*dd*dd-27*ee*bb*bb-2*cc*cc*cc)&63);}
int budget;
using key=array<int,5>;
map<key,num> counts;
void masked(box& cell,int bits,int multi,bool pending){
 int prec=64;for(int idx=1;idx<6;idx++)prec=min(prec,val(cell[idx][0]));
 int level=min(prec,val(cell[0][0]));int known=min(3,prec-level);
 num first=inv(cell[0]);int split=0;int best=6;
 for(int idx=1;idx<=5;idx++){
  for(int sec=0;sec<=idx;sec++)for(int third=0;third<=sec;third++){
   row test=add(cell[0],cell[idx]);if(sec)test=add(test,cell[sec]);if(third)test=add(test,cell[third]);
   num diff=inv(test)^first;int order=min(val(diff&15),val(diff>>4));
   if(order<best){best=order;split=idx;}
  }
 }
 if(split){
  if(min(val(first&15),val(first>>4))<best)return;
  if(bits==budget)pending=true;
  else{
   box sub=cell;sub[split]=add(cell[split],cell[split]);masked(sub,bits+1,multi,pending);
   sub[0]=add(cell[0],cell[split]);masked(sub,bits+1,multi,pending);return;
  }
 }else if(first)return;
 counts[{pending,multi,level,known,int((cell[0][0]>>level)% (num(1)<<known))}]+=num(1)<<(budget-bits);
}
struct disk{int depth;num center;bool rev;};
void visit(box cell,int bits,vector<disk> tasks,bool sol,int multi){
 while(tasks.size()){
  auto [depth,center,rev]=tasks.back();num step=num(1)<<depth;int offset=2*depth-2;
  int mask=0;
  auto read=[&](num place,bool deriv,int shift,int width){
   row vec=deriv?row{0,1,2*place,3*place*place,4*place*place*place}:row{1,place,place*place,place*place*place,place*place*place*place};if(rev)reverse(vec.begin(),vec.end());
   num images[6];int prec=64;
   for(int idx=0;idx<6;idx++){images[idx]=inner_product(vec.begin(),vec.end(),cell[idx].begin(),num(0));if(idx)prec=min(prec,val(images[idx]));}
   assert(prec>=shift && val(images[0])>=shift && shift+width<=64);
   if(prec<shift+width){for(int idx=1;idx<=5;idx++)if(val(images[idx])==prec)mask|=1<<idx;}
   return int((images[0]>>shift)%(1<<width));
  };
  bool zoom=false,ok=sol;
  if(read(center,true,depth-1,1))ok=true;
  else if(!mask){int value=read(center,false,offset,2);if(!mask){if(value==0)zoom=true;else if(value==1&&!sol){if(read(center,false,offset,3)==1)ok=true;else if(!mask)ok=read(center+step,false,offset,3)==1;}}}
  if(mask){if(bits==budget)break;row pivot=cell[__builtin_ctz(mask)];for(int idx=1;idx<=5;idx++)if(mask&(1<<idx))cell[idx]=add(cell[idx],pivot);
   visit(cell,bits+1,tasks,sol,multi);cell[0]=add(cell[0],pivot);visit(cell,bits+1,tasks,sol,multi);return;}
  tasks.pop_back();sol=ok;
  if(zoom){multi++;tasks.push_back({depth+1,center+step,rev});tasks.push_back({depth+1,center,rev});}
 }
 if(sol||tasks.size())masked(cell,bits,multi,tasks.size());
}
int main(int argc,char** argv){budget=atoi(argv[1]);box cell={};for(int idx=1;idx<6;idx++)cell[idx][idx-1]=1;
 visit(cell,0,{{1,0,true},{1,1,false},{1,0,false}},false,1);
 for(auto [state,count]:counts){for(auto digit:state)cout<<digit<<" ";cout<<count<<"\n";}
}
\end{certificate}

The next calculation uses \texttt{dyadic.dat 56} as arguments.
For each row we divide its measure by the recorded multiplicity.  On
resolved cells we average each character over the odd classes modulo
$8$ consistent with the known bits.  When no unit bit is fixed, only the
trivial character contributes, and we sum over all remaining valuations
by a geometric series.  On unresolved cells the recorded multiplicity
is a lower bound for $m_2$, so we bound the absolute contribution by
using this divisor with the positive kernel.

\begin{certificate}
from fractions import Fraction as Fr
from flint import arb
import sys
rows=[list(map(int,line.split())) for line in open(sys.argv[1])]
chars=((1,1,1,1),(1,-1,1,-1),(1,-1,-1,1),(1,1,-1,-1))
for twist in (1,-1):
 exact=[arb(0) for char in chars];err=arb(0);bulk=Fr(0);tail=Fr(0)
 for pending,multi,level,known,res,count in rows:
  mass=Fr(count,multi<<int(sys.argv[2]))
  factor=arb(str(mass))*arb(2).sqrt()**level
  if pending:
   tail+=mass
   err+=factor*(2 if known else 2+arb(2).sqrt())
  else:
   bulk+=mass
   for idx,char in enumerate(chars):
    if known:
     signs=[char[odd//2] for odd in (1,3,5,7) if odd%(1<<known)==res]
     exact[idx]+=factor*twist**level*2*sum(signs)/len(signs)
    elif not idx:exact[idx]+=factor*twist**level*(2+twist*arb(2).sqrt())
 print(twist,exact,err,float(bulk),float(tail))
 centers=(6828617742 if twist>0 else 1910648195,892103282,298818788,298818788)
 assert bulk<=Fr(3,2048)<=bulk+tail
 for entry,center in zip(exact,centers):
  assert abs(entry*10**12-center)+err*10**12 < 2447
\end{certificate}

At odd primes we specify the prime $p$, the initial multiplier of the
middle coefficient and the maximum number of subdivisions along a branch.
In the order of the odd-prime table in Lemma~\ref{lem:small}, the argument
triples are \texttt{3 3 23}, \texttt{5 1 15}, \texttt{7 1 13}, \texttt{11 1 11}, \texttt{13 1 10}, \texttt{17 1 8}, \texttt{19 1 8}, \texttt{23 1 7} and
\texttt{29 1 7}.  At $3$ we thus use $c=3c'$ with $c'$ uniform on $\Z_3$.  For each twist $z$ we apply
the factor $1-z/\sqrt p$ to both the trivial-character integral and its
error bound when forming $\mathcal A_p(z)$.

\begin{certificate}
from fractions import Fraction as Fr
from flint import arb
from collections import Counter
from functools import cache
import sys
prime,mid,limit=map(int,sys.argv[1:])
def add(left,right,mul):return tuple(first+mul*second for first,second in zip(left,right))
@cache
def vec(point,reverse,deriv):
    line = (0,1,2*point,3*point**2,4*point**3) if deriv else (1,point,point**2,point**3,point**4)
    return line[::-1] if reverse else line
@cache
def val(value):
    return 100 if not value else 0 if value%prime else 1+val(value//prime)
def char(value):return 1 if pow(value,(prime-1)//2,prime)==1 else -1
counts=Counter()
def visit(base,basis,bits,tasks,sol,mult):
    while tasks:
        depth,center,reverse=tasks[-1]
        def read(deriv,shift):
            row=vec(center,reverse,deriv)
            power=prime**shift
            vals=[sum(first*second for first,second in zip(row,coeff)) for coeff in (base,)+basis]
            assert all(number%power==0 for number in vals[1:])
            digits=[(number//power)%prime for number in vals]
            if any(digits[1:]):raise LookupError(digits[1:])
            return digits[0]
        try:
            value=read(False,2*depth-2)
            zoom=False
            if value:sol=sol or char(value)>0
            elif read(True,depth-1):sol=True
            elif not read(False,2*depth-1):zoom=True
        except LookupError as need:
            if bits==limit:break
            digits=need.args[0]
            idx=next(idx for idx,digit in enumerate(digits) if digit)
            pivot=basis[idx]
            inverse=pow(digits[idx],-1,prime)
            new=tuple(add(line,pivot,prime-1 if pos==idx else (-digit*inverse)%prime) for pos,(line,digit) in enumerate(zip(basis,digits)))
            for digit in range(prime):visit(add(base,pivot,digit),new,bits+1,tasks,sol,mult)
            return
        tasks=tasks[:-1]
        if zoom:
            mult+=1
            tasks+=tuple((depth+1,center+digit*prime**depth,reverse) for digit in range(prime))
    if tasks or sol:
        prec=min(val(line[0]) for line in basis)
        level=min(prec,val(base[0]))
        sign=0 if prec==level else char(base[0]//prime**level)
        counts[bool(tasks),mult,level,sign]+=prime**(limit-bits)
visit((0,)*5,tuple(tuple((mid if col==2 else 1)*int(col==row) for col in range(5)) for row in range(5)),0,((1,0,True),)+tuple((1,digit,False) for digit in range(prime)),False,1)
for twist in (1,-1):
    root=arb(prime).sqrt();unit=1-1/arb(prime);phase=twist/root
    total=beta=error=bulk=tail=arb(0)
    for (pending,mult,level,sign),count in counts.items():
        mass=arb(count)/mult/prime**limit
        value=mass*(root*twist)**level/(unit if sign else 1-phase)
        if pending:
            tail+=mass
            error+=mass*root**level/(unit if sign else 1-1/root)
        else:
            bulk+=mass;total+=value;beta+=sign*value
    print(prime,mid,twist,(1-phase)*total,beta,error,bulk,tail)
    pos,neg,bet,err={(3,3):(859564832,872315955,39939355,12339),(5,1):(946445241,946723068,16831984,30058),(7,1):(971852040,971911422,8985368,35226),(11,1):(988257663,988272574,3799285,33029),(13,1):(991489371,991495630,2753467,73586),(17,1):(994645759,994652832,1631316,486275),(19,1):(995724702,995729003,1314058,345861),(23,1):(995358755,995359111,904939,2385656),(29,1):(997069335,997069462,574371,1459148)}[prime,mid]
    assert abs(beta*10**9-bet)+error*10**9 < err
    assert abs((1-phase)*total*10**9-(pos if twist==1 else neg))+(1-phase)*error*10**9 < (1-phase)*err+1
    assert bulk<1-1/arb(prime)**2<bulk+tail
\end{certificate}

\subsection{Enclosures for the full family}\label{app:global}
We sum \eqref{eq:expansion} over all $12161$ odd squarefree products
$n_T\le30000$, including $1$, once for each dyadic character, computing the
$L$-values in parallel.  We compute the
remainder in \eqref{eq:tail} by subtracting $\prod_{p\in T}x_p$ from
the product bound once per retained $n_T$, independently of $\rho$.

The two results are $2048(2D^{+}(\psi_{\cE})+D^{-}(\psi_{\cE}))$ and $2048(D^{+}(\psi_{\cE})+D^{-}(\psi_{\cE}))$, in this
order.  Each line gives the interval
for the retained sum, the bound for the absolute contribution of the
omitted terms and the resulting enclosure.

\begin{certificate}
from flint import arb,ctx
from sympy import primerange,factorint
from math import prod,isqrt
from multiprocessing import Pool
ctx.prec=80
cap,P1,limit,mper=30000,31,100000,40000
def ball(mid,err=0):return arb(str(mid),str(err))
def bounds(val):return (float(val.lower()),float(val.upper()))
def sym(rad):return arb(0,rad.upper())
def leg(num,prime):return (pow(num,(prime-1)//2,prime)+1)%prime-1
def rho(idx,num):return ((1,1,1,1),(1,-1,1,-1),(1,-1,-1,1),(1,1,-1,-1))[idx][(num%8)//2]
small={3:(859564832,872315955,39939355,12339),5:(946445241,946723068,16831984,30058),7:(971852040,971911422,8985368,35226),11:(988257663,988272574,3799285,33029),13:(991489371,991495630,2753467,73586),17:(994645759,994652832,1631316,486275),19:(995724702,995729003,1314058,345861),23:(995358755,995359111,904939,2385656),29:(997069335,997069462,574371,1459148)}
def large(prime,sign,selected):
    root=arb(prime).sqrt();t=1/root;q=1/arb(prime)**2
    if selected:return ((1-1/arb(prime))+sym(1/arb(prime)+1/(root-1)))/(2*prime**2)
    return (1-3*q).union(arb(1)) if sign==1 else (1-3*q/(1-t)).union(1+3*t*q/(1-t))
def odd(prime,sign,selected):
    if prime in small:
        pos,neg,bet,err=small[prime]
        value=(ball(bet,err) if selected else ball(pos if sign==1 else neg,err*(1-sign/arb(prime).sqrt()).upper()+1))/10**9
        return value.intersection(large(prime,sign,selected)) if prime>=11 else value
    return large(prime,sign,selected)
def dyad(idx,twist):
    return ball((6828617742 if twist>0 else 1910648195,892103282,298818788,298818788)[idx],2447)/10**12
def lvalue(idx,primes):
    mod=prod(primes)*[1,4,8,8][idx]
    if mod==1:return arb('0.5').zeta()
    scale=10**18;periods=max(5,-(-mper//prod(primes)));total=0
    for digit in range(1,mod):
        if idx and digit%2==0:continue
        chi=rho(idx,digit)*prod(leg(digit,prime) for prime in primes)
        if not chi:continue
        total+=chi*(sum(isqrt(scale**2//(digit+shift*mod)) for shift in range(periods))-isqrt(scale**2*(4*digit+(4*periods-2)*mod)//mod**2))
    base=arb(periods)-arb('0.5')
    return arb(total)/scale+sym(mod*arb(periods+1)/scale+arb(mod).sqrt()/32*(1/base+arb(2)/3)/base**arb('1.5'))
def job(key):
    idx,number=key
    return key,lvalue(idx,list(factorint(number))).str(30,more=True)
def bp(prime):
    lb=1/(2*prime**2*(1-1/arb(prime).sqrt()))
    if prime not in small:return lb
    v=(ball(small[prime][2],small[prime][3])/10**9).abs_upper()
    return arb(min(v,lb.upper())) if prime>=11 else arb(v)
def xp(prime):return arb(prime).sqrt().sqrt()*bp(prime)
if __name__=="__main__":
    blocks=[n for n in range(1,cap+1,2) if all(e==1 for e in factorint(n).values())]
    with Pool(60) as pool:
        lval={key:arb(s) for key,s in pool.imap_unordered(job,[(i,n) for n in blocks for i in range(4)],chunksize=4)}
    large_primes=list(primerange(P1,limit+1));t1=1/arb(P1).sqrt()
    sigma=sum(1/arb(p)**2 for p in large_primes)+1/arb(limit)
    sigma52=sum(1/arb(p)**arb('2.5') for p in large_primes)+arb(2)/3/arb(limit)**arb('1.5')
    low,high=1-3*sigma/(1-t1),(3*sigma52/(1-t1)).exp()
    resid=prod(1+xp(p) for p in sorted(small)+large_primes)*(arb(4)/3/arb(limit)**arb('0.75')).exp()
    print('majorant',sigma,low,high)
    totals=[arb(0)]*2;tails=[arb(0)]*2
    scaled=arb(2048)/3/arb(9).zeta()
    def terms(idx,sign,twist,normal):
        actual=scaled*dyad(idx,twist)*normal
        return [(2+sign)*actual,(1+sign)*actual]
    for number in blocks:
        primes=list(factorint(number));resid-=prod(xp(p) for p in primes)
        twist=prod(leg(2,p) for p in primes)
        for idx in range(4):
            sign=rho(idx,-1)*prod(leg(-1,p) for p in primes)
            def local(prime):
                phase=rho(idx,prime)*prod(leg(prime,other) for other in primes if other!=prime)
                return odd(prime,phase,prime in primes)
            coeffs=terms(idx,sign,twist,local(3))
            common=lval[idx,number]*(1 if idx else 1-twist/arb(2).sqrt())*prod(local(p) for p in sorted((set(primes)|set(small))-{3}))
            corr=(1-3*sigma).union(arb(1)) if number==1 and idx==0 else low.union(high)
            for pos,coeff in enumerate(coeffs):totals[pos]+=common*corr*coeff
    print('residual',resid)
    for idx in range(4):
        for pos,coeff in enumerate(terms(idx,1,1,1)):
            tails[pos]+=4*arb([1,4,8,8][idx]).sqrt().sqrt()*(1 if idx else 1+1/arb(2).sqrt())*resid*high*coeff
    for total,tail in zip(totals,tails):print(bounds(total),bounds(tail),bounds(total+sym(tail)))
    assert len(blocks)==12161 and resid<arb('.00032') and sigma<arb('.0072461')
    for (lower,upper),total,tail in zip([(-373,-347),(-287,-271)],totals,tails):
        assert lower<100*(total+sym(tail))<upper
\end{certificate}

\subsection{The coefficients in Table~\ref{tab:kappa}}\label{app:table}
We combine the four intervals of Theorem~\ref{thm:compare}, the enclosure of $\eta_{\Esf}$ in Lemma~\ref{lem:sep}, $\eta_{\cE}=\zeta(10)^{-1}$ and Lemma~\ref{lem:negative} by \eqref{eq:constants}, and multiply by $c_{\delta,F}$ from \eqref{eq:density} to obtain $C^{(2)}_{\delta,F}$. The arguments are the five intervals in this order:
\texttt{-0.21643029407,-0.21643029117}, \texttt{-0.33810212099,-0.33810211748}, \texttt{-3.73,-3.47}, \texttt{-2.87,-2.71} and \texttt{0.28030876729,0.28030876739}. Each line gives the family, the sign, an enclosure of $\kappa_{\delta,F}$ and one of $C^{(2)}_{\delta,F}$.

\begin{certificate}
from flint import arb,ctx
import sys
ctx.prec=200
def iv(lo,hi):return arb(lo).union(arb(hi))
SP,SM,FP,FM,ET=[iv(*a.split(',')) for a in sys.argv[1:6]]
Cp,Cm=arb(128)/5,arb('72.3812422772853812234122099765')+arb(0,'1e-28')
eta={'all':1/arb(10).zeta(),'sf':ET}
om=5*arb(2)**(arb(7)/6)*arb(3)**(arb(3)/4)
D={'sf':(SP/512,SM/1024),'all':(FP/2048,FM/2048)}
def dens(f,F):return 4*f*eta[F]/(arb(4)**(arb(1)/3)*arb(27).sqrt())
for F in ('all','sf'):
    kp=2*om*Cp*D[F][0]/eta[F];km=om*Cm*D[F][1]/eta[F];kb=(kp+4*km)/5
    for name,k,f in (('+',kp,arb(1)/5),('-',km,arb(4)/5),('pm',kb,arb(1))):
        C=dens(f,F)*k
        print(F,name,'kappa',k.lower().str(15,radius=False),k.upper().str(15,radius=False),"C2",C.lower().str(15,radius=False),C.upper().str(15,radius=False))
        assert k<0
\end{certificate}

\subsection{Invariants, periods and phases}\label{app:checks}
We check the sign of $J$ in the period identity of Lemma~\ref{lem:vol}
on the quartic $x^4+x^2y^2+y^4$.  Its invariants are $(13,70)$.
Numerical quadrature gives the projective period
\[
  2\int_0^\infty\frac{\dd x}{\sqrt{1+x^2+x^4}}
  \simeq 3.37150070962519.
\]
This agrees with $\Omega(E^{13,70})$, whereas
$\Omega(E^{13,-70})\simeq4.31303129499929$.

For the phase identity in \eqref{eq:expansion} we compare direct
evaluation on the unit parts of the leading coefficient with evaluation
by prime powers.  We take both signs, exponents $0\le k\le3$ at two
and exponents $0\le j_p\le2$ at each of $3,5,7$.  The eight subsets
$T\subseteq\{3,5,7\}$ and four choices of $\rho$ give
$2\cdot4\cdot3^3\cdot8\cdot4=6912$ comparisons in all.  We also check
the discriminant and height scalings and compute the determinant
$-1/27$ of the differential of the cubic section in the column order
of Lemma~\ref{lem:vol}.

\begin{certificate}
from sympy import symbols,expand,Rational
from mpmath import mp
from itertools import product
aa,bb=symbols('aa bb');ii,jj=-48*aa,-1728*bb
assert expand((4*ii**3-jj**2)/27-4096*(-4*aa**3-27*bb**2))==0
assert 48**3//4==1728**2//108==27648
assert Rational(3804,576)-Rational(83,16)-Rational(30,72)==1
mp.dps=32
print(2*mp.quad(lambda arg:1/mp.sqrt(1+arg**2+arg**4),[0,1,mp.inf]))
for invj in (70,-70):
    roots=mp.polyroots([1,0,-mp.mpf(13)/3,-mp.mpf(invj)/27])
    print(4*mp.ellipk((roots[1]-roots[0])/(roots[2]-roots[0]))/mp.sqrt(roots[2]-roots[0]))
def leg(num,prime):return (pow(num,(prime-1)//2,prime)+1)%prime-1
primes=(3,5,7);count=0
for sign,dyad,powers,mask,char in product((1,-1),range(4),product(range(3),repeat=3),range(8),((1,1,1,1),(1,-1,1,-1),(1,-1,-1,1),(1,1,-1,-1))):
    def rho(num):return char[(num%8)//2]
    lead=sign*2**dyad*mp.fprod([prime**power for prime,power in zip(primes,powers)])
    lead=int(lead)
    selected=[prime for idx,prime in enumerate(primes) if mask>>idx&1]
    direct=rho(lead//2**dyad);factored=rho(sign)
    for prime,power in zip(primes,powers):
        if prime in selected:
            direct*=leg(lead//prime**power,prime)
            factored*=leg(sign,prime)*leg(2,prime)**dyad
        factored*=rho(prime)**power
        for other in selected:
            if prime!=other:factored*=leg(prime,other)**power
    assert factored==direct
    count+=1
print(count)

from sympy import Matrix, diff
x,y,invI,invJ=symbols('x y invI invJ')
form=x**3*y-invI*x*y**3/3-invJ*y**4/27
columns=[x*diff(form,x)-2*form,x*diff(form,y),y*diff(form,x),diff(form,invI),diff(form,invJ)]
assert Matrix([[expand(col).coeff(x,4-j).coeff(y,j) for col in columns] for j in range(5)]).det()==-Rational(1,27)
assert count==6912
\end{certificate}

\end{document}